\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{float}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,decorations.pathmorphing,decorations.pathreplacing,patterns,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={No percolation at criticality for the Poisson Boolean model in every dimension},pdfauthor={Yan Ru Pei},pdfkeywords={Boolean model, continuum percolation, critical percolation, continuity of the phase transition, gluing inequality, finite-size criterion}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{claim}{Claim}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\lr}{\leftrightarrow}
\newcommand{\nlr}{\mathrel{\not\leftrightarrow}}
\newcommand{\Lam}{\Lambda}
\newcommand{\cG}{\mathcal G}
\newcommand{\cK}{\mathcal K}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\fo}{\mathfrak o}
\newcommand{\Perc}{\mathrm{Perc}}
\newcommand{\Dense}{\mathrm{Dense}}
\newcommand{\Succ}{\mathrm{Succ}}
\newcommand{\Bl}{\mathrm{Bl}}
\newcommand{\Rev}{\mathrm{Rev}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\logs}{\log^{*}}
\newcommand{\paperdoi}{10.5281/zenodo.24263989}
\newcommand{\companiondoi}{10.5281/zenodo.24263987}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{No percolation at criticality for the Poisson Boolean model\\ in every dimension}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/\paperdoi}{doi:\paperdoi}}

\begin{document}
\maketitle

\begin{abstract}
In the Poisson Boolean model, balls of a fixed radius are centred at the points of a homogeneous
Poisson process of intensity $\lambda$ in $\R^d$. We prove that for every $d\ge2$ there is almost
surely no unbounded occupied component at the critical intensity $\lambda_c$, and that the same holds
when the radii are independent and identically distributed with bounded support. In particular the
capacity functional of the infinite cluster is continuous at the critical intensity. This was known in
$d=2$ and, through the lace expansion, above an unquantified dimension; in the intermediate dimensions
it has been stated as open. The proof carries over to the continuum a recent self-contained proof of
$\theta(p_c)=0$ for Bernoulli percolation on $\Z^3$, which runs the finite-size reduction of Kozma and
Nitzan with a gluing inequality for independent percolation on finite graphs. We transfer that
inequality to Poisson processes by discretizing a bounded region, and we replace the count of entrance
edges into a box by the volume of an entrance region, whose emptiness has an exact Poisson cost. The
proof uses no uniqueness theorem and no slab theorem. The critical hypothesis enters only through finitely
many crossing probabilities of boxes, so the same argument is a finite-size criterion for
supercriticality. Combined with independent annuli, it gives for the fixed-radius model an explicit
bound of type $\exp(-c\log^*N)$ on the probability that the cluster of the origin reaches distance $N$
at $\lambda_c$, with explicit $c=c(d)>0$, and an explicit modulus of continuity of the percolation
function at $\lambda_c$.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The Boolean model and the main results}\label{sec:main}

Fix $d\ge2$. For a locally finite set $\omega\subset\R^d$ let $\cG(\omega)$ be the graph with vertex set
$\omega$ and an edge between distinct $x,y\in\omega$ whenever $|x-y|\le1$, where $|\cdot|$ is the Euclidean
norm. Equivalently, $x$ and $y$ are adjacent when the closed balls $B(x,\frac12)$ and $B(y,\frac12)$
intersect. Let $\Pp_\lambda$ be the law of a homogeneous Poisson process $\eta$ of intensity
$\lambda\ge0$ on $\R^d$. The occupied set of the \emph{Poisson Boolean model} is
$O(\eta)=\bigcup_{x\in\eta}B(x,\frac12)$; any other fixed radius reduces to this one by scaling. Let
\[
\Perc=\{\cG(\eta)\text{ has an infinite connected component}\},\qquad
\lambda_c=\inf\{\lambda\ge0:\Pp_\lambda(\Perc)>0\}.
\]
Since $\eta$ is locally finite, $\Perc$ is the event that $O(\eta)$ has an unbounded connected
component. It is classical that $0<\lambda_c<\infty$ for $d\ge2$~\cite{MeesterRoy1996}; explicit bounds
are in Lemma~\ref{lem:lambda-bounds}. The basic question about the transition is whether
$\Pp_{\lambda_c}(\Perc)=0$. Dereudre and Penrose call it ``the classic open problem of proving
non-percolation at the critical point''~\cite[p.~3]{DereudrePenrose2018}.

\begin{theorem}\label{thm:fixed}
Let $d\ge2$ and suppose $\lambda_c<\infty$. Then $\Pp_{\lambda_c}(\Perc)=0$: at the critical intensity
the Poisson Boolean model with balls of a fixed radius has almost surely no unbounded occupied
component.
\end{theorem}

The hypothesis holds: $\lambda_c<\infty$ is classical~\cite{MeesterRoy1996}, also for the random radii of
Theorem~\ref{thm:radii} below (explicitly, Lemma~\ref{lem:lambda-bounds} for a fixed radius); we keep it only
because the proof takes it as an input. For $d=2$ the theorem is due to Roy~\cite{Roy1990}, and for $d\ge d^*$,
with $d^*$ unquantified, it follows from the lace expansion~\cite{HeydenreichHofstadLastMatzke2026}; it is new for
$3\le d<d^*$ (Section~\ref{sec:earlier}). Let $\theta(\lambda)$ be the probability that the component of $0$ in $\cG(\eta\cup\{0\})$ is
infinite.

\begin{corollary}\label{cor:continuity}
Let $d\ge2$. Then $\theta(\lambda_c)=0$ and $\theta(\lambda)\to0$ as $\lambda\downarrow\lambda_c$.
\end{corollary}

The same holds when the balls have random radii. Let $\nu$ be a probability measure on $[0,\infty)$
with bounded support and $\nu\ne\delta_0$, and fix $\rho_{\max}<\infty$ with
$\nu([0,\rho_{\max}])=1$. The points of $\eta$ now carry independent radii $\rho_x$ of law $\nu$, so
that $\eta$ is a Poisson process on $\R^d\times[0,\rho_{\max}]$ of intensity $\lambda\,dx\otimes\nu(d\rho)$,
and two marked points are adjacent, $(x,\rho_x)\sim(y,\rho_y)$, whenever $|x-y|\le\rho_x+\rho_y$. This is
the intersection graph of the balls $B(x,\rho_x)$. $\Perc$ and $\lambda_c$ are defined as before.

\begin{theorem}\label{thm:radii}
Let $d\ge2$ and suppose $\lambda_c<\infty$. Then $\Pp_{\lambda_c}(\Perc)=0$ for the Poisson Boolean
model with independent radii of law $\nu$ as above (bounded support, $\nu\ne\delta_0$).
\end{theorem}

Theorem~\ref{thm:radii} confirms a belief recorded by Last, Penrose and Zuyev about the capacity functional
of the infinite cluster~\cite{LastPenroseZuyev2017} (Corollary~\ref{cor:capacity}). In their notation, $F$ is a finite nonzero measure on
$[0,\infty)$ with bounded support and $F(\{0\})=0$; under $\Pp_{tF}$ the balls $B(x,r)$ have centres and
radii given by a Poisson process on $\R^d\times[0,\infty)$ of intensity $t\,dx\,F(dr)$; $Z_\infty$ is the
union of the unbounded components of their union; and, for compact $L\subset\R^d$,
\[
\theta_L(tF)=\Pp_{tF}(L\cap Z_\infty\ne\varnothing),\qquad \theta(tF)=\theta_{\{0\}}(tF),\qquad
t_c(F)=\sup\{t\ge0:\theta(tF)=0\}.
\]
This $\theta(tF)$, the probability that the origin is covered by an unbounded component, is a different function
from $\theta(\lambda)$ above, where the origin is added as a point.

\begin{corollary}\label{cor:capacity}
Let $d\ge2$, let $F$ be as above and let $L\subset\R^d$ be compact. Then $t\mapsto\theta_L(tF)$ vanishes
on $[0,t_c(F)]$ and is continuous on $[0,\infty)$. If $L\ne\varnothing$, it is not differentiable at
$t_c(F)$.
\end{corollary}

Last, Penrose and Zuyev proved that $\theta_L(tF)$ is infinitely differentiable for
$t>t_c(F)$~\cite[Theorem~3.2]{LastPenroseZuyev2017}, and they wrote that it is ``believed to be continuous
at the critical value''~\cite[Remark~3.5]{LastPenroseZuyev2017}, in which case it cannot be differentiable
there. Corollary~\ref{cor:capacity} confirms both. In $d=2$ it was already immediate from the planar
result $\theta(t_c(F)F)=0$~\cite[Theorem~4.5]{MeesterRoy1996}, as~\cite[p.~5]{LastPenroseZuyev2017} notes
for $\theta$.

\paragraph{An explicit rate.} For the fixed-radius model the proof gives more. The hypothesis
``percolation at $\lambda_c$'' enters only through finitely many crossing probabilities of boxes, so the
argument is a finite-size criterion: a crossing probability close to $1$ at intensity $\lambda$ forces
$\lambda>\lambda_c$ (Proposition~\ref{prop:fsc}). At $\lambda_c$ these crossing probabilities are
therefore bounded away from $1$, and independent annuli turn this into a rate. To state it, let
$\Lam_b(u)=\{x\in\R^d:|x-u|_\infty\le b\}$ and $\Lam_b=\Lam_b(0)$, and let
\[
\theta_N(\lambda)=\Pp_\lambda\bigl(0\text{ is joined in }\cG(\eta\cup\{0\})\text{ to a point outside }\Lam_N\bigr),
\]
which decreases to $\theta(\lambda)$ as $N\to\infty$. Let $\logs x=\min\{j\ge0:\ln^{(j)}x\le1\}$, where
$\ln^{(j)}$ is the $j$-fold natural logarithm.

\begin{theorem}\label{thm:rate}
Let $d\ge2$ and put
\[
c_*(d)=(\gamma_d/2)^{\kappa_d},\qquad\text{where}\quad\kappa_d=d\,2^d,\quad\gamma_d=\frac{\beta_d^2}{50},\quad
\beta_d=\frac{\delta^2}{5(d+10)},\quad\delta=5\cdot10^{-9}.
\]
There is an explicit integer $j_1(d)$ (Lemma~\ref{lem:count}), with $j_1(d)=5$ for $2\le d\le6$ and
$j_1(d)=6$ for $7\le d\le12$ and for $d=20$, such that for every $N\ge1$
\[
\theta_N(\lambda_c)\le\bigl(1-c_*(d)\bigr)^{\lfloor(\logs N+2-j_1(d))/3\rfloor}.
\]
In particular, for $2\le d\le6$ and $\logs N\ge3$,
\[
\theta_N(\lambda_c)\le\bigl(1-c_*\bigr)^{\lfloor(\logs N-3)/3\rfloor}\le\exp\bigl(-c_*\lfloor(\logs N-3)/3\rfloor\bigr).
\]
\end{theorem}

The constants are astronomically small ($c_*(3)=(\gamma_3/2)^{24}$ with $\gamma_3\approx3\cdot10^{-39}$),
and we have made no attempt to improve them. For $2\le d\le6$ the bound is nontrivial only once $\logs N\ge6$,
that is, $N>\exp^{(5)}(1)\approx e^{e^{3.8\cdot10^6}}$, where $\exp^{(5)}$ is the $5$-fold exponential. The point
is that the rate is explicit and of type $\exp(-c\logs N)$. Section~\ref{sec:proof-rate} proves the sharper bound
$(1-c_*)^{k(N)}$, where $k(N)$ is the number of explicit scales below $N$. The proof uses neither
Theorem~\ref{thm:fixed} nor a $0$--$1$ law, so it reproves $\theta(\lambda_c)=0$ with a rate, given the gluing
input (Theorem~\ref{thm:failure-graph}). Two consequences follow directly.

\begin{corollary}[modulus of continuity]\label{cor:modulus}
Let $d\ge2$. For $\lambda>\lambda_c$ and $n\ge1$,
$\theta(\lambda)\le\theta_n(\lambda_c)+(\lambda-\lambda_c)(2n+2)^d$. Hence, for $\varepsilon\in(0,1]$,
\[
\theta(\lambda_c+\varepsilon)\le\bigl(1-c_*\bigr)^{\lfloor(\logs(\varepsilon^{-1/(2d)})+1-j_1(d))/3\rfloor}+4^d\sqrt\varepsilon.
\]
\end{corollary}

\begin{corollary}[occupied set]\label{cor:occupied}
Let $d\ge2$ and $N\ge2$. Then
\begin{multline*}
\Pp_{\lambda_c}\bigl(0\in O(\eta)\text{ and the component of }O(\eta)\text{ containing }0\text{ meets }\R^d\setminus\Lam_N\bigr)\\
\le\bigl(1-c_*\bigr)^{\lfloor(\logs(N-1)+2-j_1(d))/3\rfloor}.
\end{multline*}
\end{corollary}

The function $\theta$ grows at least linearly to the right of $\lambda_c$. Duminil-Copin, Raoufi and
Tassion~\cite[Theorem~1]{DuminilCopinRaoufiTassion2020} prove this mean-field lower bound for the occupied set,
that is, for $\theta^O(\lambda)=\Pp_\lambda(0$ lies in an unbounded component of $O(\eta))$ (for bounded radii see
also~\cite[Theorem~3.4]{LastPenroseZuyev2017}), and it transfers to $\theta$. Indeed, a ball $B(x,\frac12)$ that
covers $0$ has $|x|\le\frac12$, and if its component of $O(\eta)$ is unbounded, then $x$ lies in an infinite
component of $\cG(\eta)$; so the Mecke formula and stationarity give
\[
\theta^O(\lambda)\le\E_\lambda\#\bigl\{x\in\eta:|x|\le\tfrac12,\ x\text{ lies in an infinite component of }\cG(\eta)\bigr\}
=\lambda\,\omega_d2^{-d}\,\theta(\lambda),
\]
where $\omega_d$ is the volume of the Euclidean unit ball. So Corollary~\ref{cor:modulus} brackets
$\theta(\lambda_c+\varepsilon)$ between a linear function and an explicit function that tends to $0$, though very
slowly.

\subsection{Earlier results}\label{sec:earlier}

\paragraph{The Boolean model.} In $d=2$, Roy~\cite{Roy1990} proved that there is no unbounded occupied
component at $\lambda_c$ for bounded radii (see also~\cite[Theorem~4.5]{MeesterRoy1996}), and
Alexander~\cite{Alexander1996} developed the corresponding Russo--Seymour--Welsh theory. In high
dimensions, Heydenreich, van der Hofstad, Last and Matzke proved mean-field behaviour for the random
connection model by the lace expansion~\cite[Theorem~1.3]{HeydenreichHofstadLastMatzke2026}. Their class
contains the fixed-radius Boolean model, and their theorem includes $\theta(\lambda_c)=0$ for all
$d\ge d^*$, for some $d^*>6$ that is not quantified: ``we give no quantitative bound on the dimension
$d$''~\cite[\S1.4]{HeydenreichHofstadLastMatzke2026}. Dickson and Heydenreich obtained the same
conclusion for $d\ge d^*$ for a class of marked models that includes some Boolean models with bounded random
radii (radii bounded above and below)~\cite[Proposition~2.6]{DicksonHeydenreich2026}. Between these regimes the question has been stated
as open. Last, Penrose and Zuyev write that $\theta(\lambda_c)=0$ is known for $d=2$ ``and this is
commonly believed to be true for $d\ge3$ too''~\cite[p.~5]{LastPenroseZuyev2017}, and they record the
expected continuity of the capacity functional at $\lambda_c$ as a belief~\cite[Remark~3.5]{LastPenroseZuyev2017};
see also~\cite[p.~3]{DereudrePenrose2018}. We found no proof of Theorem~\ref{thm:fixed} for any
$3\le d<d^*$. Since $d^*$ is not quantified, Theorems~\ref{thm:fixed} and~\ref{thm:radii} are new in every
dimension $d\ge3$ in which the lace-expansion results are not known to apply.

Several other properties of the critical Boolean model are known in all dimensions. The function
$\theta$ is continuous at every $\lambda\ne\lambda_c$ and right-continuous everywhere, for bounded
radii~\cite[Theorem~3.9]{MeesterRoy1996} (as recorded in~\cite[p.~5]{LastPenroseZuyev2017}); the phase
transition is sharp~\cite{DuminilCopinRaoufiTassion2020}; and continuum versions of the slab theorem of
Grimmett and Marstrand hold at strictly supercritical intensities~\cite{Tanemura1993,LastPenroseZuyev2017,Penrose2025}.
We use none of these in the proofs of Theorems~\ref{thm:fixed}, \ref{thm:radii} and~\ref{thm:rate}, of
Corollaries~\ref{cor:continuity}, \ref{cor:modulus} and~\ref{cor:occupied}, or of Corollary~\ref{cor:capacity}
on $[0,t_c(F)]$. In particular the continuum slab theorems concern intensities above $\lambda_c$ and could not
be applied at $\lambda_c$. Corollary~\ref{cor:capacity} above $t_c(F)$, and its non-differentiability at
$t_c(F)$, rest on~\cite[Theorem~3.2]{LastPenroseZuyev2017} and~\cite[Theorem~3.4, (3.7)]{LastPenroseZuyev2017};
between them, the proofs of these use uniqueness of the unbounded component, the slab
theorem~\cite[Theorem~3.7]{LastPenroseZuyev2017} (through~\cite[Lemmas~4.1 and~4.2]{LastPenroseZuyev2017}) and
the BK inequality.

The explicit rate of Theorem~\ref{thm:rate} is of interest for $3\le d<d^*$ only. In $d=2$, Ahlberg, Tassion
and Teixeira~\cite{AhlbergTassionTeixeira2018} prove polynomial decay of the one-arm probability at
$\lambda_c$, far better than Theorem~\ref{thm:rate}; Russo--Seymour--Welsh theory for the Boolean model goes
back to~\cite{Roy1990,Alexander1996}. In high dimensions one expects the lace expansion to give polynomial
bounds too.

\paragraph{Lattice percolation.} For Bernoulli percolation on $\Z^d$, $\theta(p_c)=0$ was proved in
$d=2$ by Harris and Kesten for bond percolation~\cite{Harris1960,Kesten1980}, and in high dimensions by the lace
expansion~\cite{HaraSlade1990,FitznerHofstad2017}. Kozma and Nitzan~\cite{KozmaNitzan2024} reduced the
remaining dimensions to a correlation inequality for independent percolation on finite graphs, which
has since been proved in several forms~\cite{Leder2026,OpenAIZ3,BlancRenaudie2026,Gouere2026}. The
self-contained proof for bond and site percolation on $\Z^3$ in~\cite{OpenAIZ3} avoids the uniqueness
and slab inputs of~\cite[\S4]{KozmaNitzan2024}; a related argument, for bond percolation and with further
inputs, treats quasi-transitive graphs with $p_c<1$~\cite{OpenAIQT}.
The same architecture was adapted to long-range percolation in~\cite{Pei2026LR} (and, in $d=2$, by
other methods in~\cite{AngelEtAl2026}). In a companion paper~\cite{PeiRate} we extract a finite-size
criterion from the lattice proof and obtain an explicit rate of the same type for the one-arm
probability of Bernoulli percolation on $\Z^d$, $d\ge3$. Theorem~\ref{thm:rate} is the continuum
counterpart.

\subsection{Idea of the proof}\label{sec:ideas}

\begin{figure}[tp]
\centering
\newcommand*{\rmloc}[1]{\\[1pt]{\tiny\color{black!75}#1}}%
\begin{NoHyper}%
\begin{tikzpicture}[
  x=1cm, y=1cm, font=\scriptsize,
  execute at begin node={\thickmuskip=5mu\medmuskip=4mu\relax},
  >={Stealth[length=1.5mm,width=1.1mm]},
  thmlook/.style={fill=black!80, draw=black, line width=0.8pt},
  ourslook/.style={rounded corners=1.3mm, fill=black!16, draw=black, line width=0.6pt},
  knownlook/.style={fill=white, draw=black, line width=0.4pt},
  redolook/.style={fill=white, draw=black, line width=0.45pt,
    path picture={\draw[black, line width=0.45pt]
      ([shift={(1.6pt,1.6pt)}]path picture bounding box.south west) rectangle
      ([shift={(-1.6pt,-1.6pt)}]path picture bounding box.north east);}},
  box/.style={rectangle, align=center, text width=2.75cm, inner xsep=1.2pt, inner ysep=1.5pt,
    minimum height=0.9cm},
  wide/.style={text width=4.37cm},
  narrow/.style={text width=2.55cm},
  thm/.style={box, wide, thmlook, text=white, font=\scriptsize\bfseries},
  ours/.style={box, ourslook},
  known/.style={box, knownlook},
  redo/.style={box, redolook, inner xsep=2.6pt, inner ysep=2.8pt},
  sw/.style={rectangle, minimum width=0.5cm, minimum height=0.3cm, inner sep=0pt},
  lg/.style={anchor=west, inner sep=2pt, text height=1.6ex, text depth=0.3ex},
  use/.style={->, line width=0.5pt, draw=black!80},
  col/.style={rounded corners=2.5mm, fill=black!3, draw=black!30, line width=0.4pt},
]
\draw[col] (1.20,0.85) rectangle (8.70,-9.75);
\draw[col] (9.45,0.85) rectangle (16.15,-4.45);
\node[thm] (T1) at (4.95,0) {Theorems~\ref{thm:fixed}, \ref{thm:radii}\\ no unbounded component\\ at $\lambda_c$};
\node[redo] (SL) at (3.10,-1.8) {Slab estimates\\ at $\lambda_c$\rmloc{\cite[Lem.~3.3]{OpenAIZ3}; here Lem.~\ref{lem:slab-crit}}};
\node[redo] (P) at (6.80,-1.8) {Slab estimates at $\lambda$\\ imply percolation\\ below $\lambda$\rmloc{\cite[\S\S4--6]{OpenAIZ3}; here Prop.~\ref{prop:core}}};
\node[redo] (EX) at (6.80,-3.6) {Promise-keeping\\ exploration\rmloc{\cite[\S6]{OpenAIZ3}; here Sec.~\ref{sec:exploration}}};
\node[redo] (RE) at (6.80,-5.4) {Relay between\\ coarse cubes\rmloc{\cite[Lem.~5.1]{OpenAIZ3}; here Lem.~\ref{lem:relay}}};
\node[redo] (XT) at (6.80,-7.2) {Extension: entrance\\ volume, dense seeds\rmloc{\cite[Lem.~4.1]{OpenAIZ3}; here Lem.~\ref{lem:extension}}};
\node[ours] (GL) at (3.10,-7.2) {Failure comparison\\ for Poisson processes\rmloc{here Lem.~\ref{lem:gluing}}};
\node[known] (GF) at (3.10,-9.0) {Failure comparison\\ on finite graphs\rmloc{\cite[Cor.~2.3]{OpenAIZ3}}};
\draw[use] (SL) -- (SL |- T1.south);
\draw[use] (P) -- (P |- T1.south);
\draw[use] (EX) -- (P);
\draw[use] (RE) -- (EX);
\draw[use] (XT) -- (RE);
\draw[use] (GL) -- (XT);
\draw[use] (GF) -- (GL);
\node[thm] (T2) at (12.80,0) {Theorem~\ref{thm:rate}, Cors.~\ref{cor:modulus}, \ref{cor:occupied}\\ explicit rate at $\lambda_c$,\\ fixed radius};
\node[ours, narrow] (FS) at (11.20,-1.8) {Finite-size\\ criterion\rmloc{here Prop.~\ref{prop:fsc}}};
\node[redo] (CV) at (14.40,-1.8) {Annulus converter,\\ buffer of width $1$\rmloc{\cite{PeiRate}; here Lem.~\ref{lem:converter}}};
\node[ours, narrow] (LB) at (12.80,-3.6) {Explicit bounds\\ on $\lambda_c$\rmloc{here Lem.~\ref{lem:lambda-bounds}}};
\draw[use] (FS) -- (FS |- T2.south);
\draw[use] (CV) -- (CV |- T2.south);
\draw[use] (LB) -- (LB |- T2.south);
\draw[use] (P.east) -- (FS.west);
\node[sw, thmlook]  (g1) at (1.65,-10.35) {}; \node[lg] at (g1.east) {main theorem};
\node[sw, ourslook] (g2) at (4.55,-10.35) {}; \node[lg] at (g2.east) {our ingredient};
\node[sw, knownlook] (g4) at (1.65,-10.85) {}; \node[lg] at (g4.east) {existing result};
\node[sw, redolook]  (g5) at (4.55,-10.85) {}; \node[lg] at (g5.east) {existing result or method, adapted to the continuum or to a rate};
\draw[use]  (1.40,-11.35) -- (1.90,-11.35) node[lg] {used in proof};
\end{tikzpicture}%
\end{NoHyper}
\caption{How Theorems~\ref{thm:fixed}, \ref{thm:radii} and~\ref{thm:rate} are proved. A solid arrow
means that its source is used in the proof of its target; only the main dependencies are drawn. Box
styles give provenance, and grey labels give the source of each adapted step and where it is proved
here. The modifications are listed in Section~\ref{sec:ideas}.}
\label{fig:roadmap}
\end{figure}

We follow the self-contained proof of $\theta(p_c)=0$ for Bernoulli percolation on $\Z^3$
in~\cite{OpenAIZ3}. It builds on the renormalization scheme of Kozma and
Nitzan~\cite[\S4]{KozmaNitzan2024}, the seed-and-layer method of Grimmett and
Marstrand~\cite{GrimmettMarstrand1990}, and the gluing inequality of Kozma--Nitzan type proved
in~\cite{OpenAIZ3}. Figure~\ref{fig:roadmap} shows the structure. Assume, for a contradiction, that
$\Pp_{\lambda_c}(\Perc)>0$.
\begin{enumerate}
\item \emph{Slab estimates at $\lambda_c$.} A large \emph{seed} box $\Lam_m(u)$ is joined, with
probability close to $1$, to each of the $\kappa_d=d\,2^d$ orthant pieces of the boundary of any larger
concentric cube. This uses the $0$--$1$ law, symmetry and Harris's inequality. Only two cube radii are
needed later, so these finitely many local estimates persist at some $q<\lambda_c$.
\item \emph{Extension.} At $q$, a connection from a far point $o$ to a box $B$ continues, with small
failure probability, to any target $T$ that contains one orthant piece of a cube around every possible
seed position near $B$. The cluster of $o$ can enter a neighbourhood of $B$ in many places; at each of
them a seed is tried, and a successful seed is a \emph{relay} that reaches $T$ with high probability. The
gluing inequality turns ``every relay reaches $T$ with high probability'' into ``$o$ reaches $T$ if it
reaches a relay''.
\item \emph{Relay.} A fixed number of extensions moves a connection from the inner box of one coarse
cube to the inner box of a neighbouring one.
\item \emph{Exploration.} Coarse cubes indexed by $\Z^2$ are explored one at a time while a conditional
promise is kept for each pending cube. A planar contour count then yields an infinite cluster at
$q<\lambda_c$, a contradiction.
\end{enumerate}
No uniqueness theorem and no slab theorem enters, and the argument is the same in every $d\ge2$.

Four features of the lattice proof need a substitute in the continuum.

\emph{Gluing.} We use the gluing inequality in the form of a \emph{failure comparison} for independent
percolation on finite graphs (Theorem~\ref{thm:failure-graph}): if every vertex of $A$ reaches $T$ with
probability at least $1-b$, then $o$ reaches $A$ but not $T$ with probability at most $b$. We need it for a
Poisson process with finitely many fixed points (Lemma~\ref{lem:gluing}). We partition a bounded region into
small cells, each of which is a site of a finite graph, open when it contains a point; on an event of
probability close to $1$ this site model reproduces the continuum connections exactly. A global
discretization would not do: the discretized model has its own critical point, and $\theta(p_c)=0$ for it
says nothing at $\lambda_c$. We discretize only the finite-graph inequality, whose hypothesis and conclusion
involve finitely many cells and fixed points, so no critical point has to be matched. The inequality needs each independent variable to act as a
single site or hyperedge; it fails for monotone, positively associated models in which one variable
controls two disjoint connections (Example~\ref{ex:shared}).

\emph{Exits.} A continuum path leaving a cube need not stop on its boundary: it jumps. Its first point
outside $\Lam_\ell(u)$ lies in the shell $\Lam_{\ell+1}(u)\setminus\Lam_\ell(u)$, which is covered by
$\kappa_d$ \emph{outer orthant slabs} of thickness~$1$ (Figure~\ref{fig:slabs}). These replace the
quarter-faces of the lattice proof.

\emph{Entrances.} In the lattice extension lemma one chooses a layer $B^{(j)}$ around $B$ (the box $B$
enlarged by $j$) at which the cluster of $o$ outside $B^{(j)}$ has many entrance edges, because closing few
entrance edges is cheap. In the continuum there are no entrance edges to close: the cluster of $o$ can come
within distance $1$ of $B^{(j)}$ anywhere, and what blocks it is the absence of points in a region. We use
instead the \emph{entrance region}
\[
W_j=\{y\in B^{(j)}:\dist(y,\cK_j)\le1\},
\]
where $\cK_j$ is the cluster of $o$ built from the points outside $B^{(j)}$
(Figure~\ref{fig:extension}). Given the configuration outside $B^{(j)}$, the probability that $W_j$
contains no point is exactly $e^{-q|W_j|}$; layers at distance at least $1$ give disjoint blocking
events, so $|W_j|$ is small only rarely. When $|W_j|$ is large, we try seeds in a fixed family of boxes
covering $B^{(j)}$. A seed is a \emph{dense} box, one in which every small subcube contains a point, so
that all its points are connected. Unlike the lattice proof, the event that a seed succeeds is an event
of the configuration inside $B^{(j)}$ and is correlated with the quality of the relay it produces; we
replace exact independence by Harris's inequality for Poisson processes (Claim~\ref{cl:quality}).

\emph{Exploration.} The restrictions of $\eta$ to disjoint cubes are independent, so there are no
interface variables to track; the root event is a dense root cube together with a promise for its four
neighbours.

\emph{The rate.} The hypothesis $\Pp_{\lambda_c}(\Perc)>0$ is used only in Step~1, to produce the
slab estimates at radii $2r$ and $10r-1$. Steps~2--4 work at any intensity $\lambda$ at which these
estimates hold (Proposition~\ref{prop:core}). A crossing of the annulus $\Lam_{10r-1}\setminus\Lam_m$
implies a crossing to one outer orthant slab at each of the two scales (Lemma~\ref{lem:exit}), and Harris's
inequality and symmetry then give every slab (Lemma~\ref{lem:sqrt}). So we obtain a finite-size criterion
(Proposition~\ref{prop:fsc}): if $\Pp_\lambda(\Lam_m$ is joined to $\R^d\setminus\Lam_{10r-1})>1-c_*$,
then $\lambda>\lambda_c$. At $\lambda_c$ each such crossing probability is at most $1-c_*$. Crossings
of annuli at a sequence of scales $m_0<m_1<\dots$ use the points of disjoint annuli, because a gap of
width~$1$ between consecutive annuli cannot be jumped, so they are independent, and a path from $0$ to
distance $N$ crosses all of them (Lemma~\ref{lem:converter}). This is the continuum form of the annulus
converter of~\cite{PeiRate}. Explicit bounds on $\lambda_c$ (Lemma~\ref{lem:lambda-bounds}) make the scales
explicit. Each scale is roughly a triple exponential of the previous one, which gives about $\logs N/3$
scales below $N$.

\subsection{Organization}

Section~\ref{sec:prelim} collects the facts about Poisson processes that we use and the two inputs
from~\cite{OpenAIZ3}. Section~\ref{sec:gluing} proves the continuum failure comparison.
Section~\ref{sec:slabs} introduces the outer orthant slabs and states the core proposition, which
Sections~\ref{sec:extension} and~\ref{sec:exploration} prove. Section~\ref{sec:proofA} proves
Theorem~\ref{thm:fixed} and Corollary~\ref{cor:continuity}, and Section~\ref{sec:radii} proves
Theorem~\ref{thm:radii} and Corollary~\ref{cor:capacity}. Section~\ref{sec:rate} proves Theorem~\ref{thm:rate} and its corollaries.
Section~\ref{sec:remarks} records where each hypothesis is used, tests the argument against models in
which the conclusion fails, and lists open problems. Appendix~\ref{app:relay} contains the relay
geometry and Appendix~\ref{app:count} the count of scales.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Notation.} We write $|x|$ for the Euclidean norm and $|x|_\infty$ for the sup norm on $\R^d$,
so $|x|_\infty\le|x|$, and $\Lam_b(u)=\{x:|x-u|_\infty\le b\}$, $\Lam_b=\Lam_b(0)$. A \emph{box} is a set
$B=\prod_{h=1}^d[a_h,b_h]$ with $a_h\le b_h$, and $B^{(j)}=\prod_h[a_h-j,b_h+j]$ for $j\ge0$. For a Borel
set $G$, $|G|$ is its Lebesgue measure.

\paragraph{Connections.} For a locally finite configuration $\omega\subset\R^d$ and a Borel set $G$, put
$\omega_G=\omega\cap G$. For $x\in\omega_G$ and a Borel set $T$, ``$x\lr T$ in $G$'' means that some
$y\in\omega_G\cap T$ lies in the component of $x$ in $\cG(\omega_G)$; $y=x$ is allowed. ``$x\lr y$ in $G$'' is
the case $T=\{y\}$. Without ``in $G$'' the whole configuration is meant. For a finite set $A\subset\omega$,
``$x\lr A$'' means $x\lr a$ for some $a\in A$. All these events are measurable and increasing in $\omega$
(for marked points $x,a$ that belong to the configuration).

\paragraph{Environments.} An \emph{environment} is a pair $(F,H)$ of a finite set $F\subset\R^d$ and a
bounded Borel set $H\subset\R^d$. Under $\Pp^{F,H}_\lambda$ the configuration is $\omega=F\cup\eta_H$, where
$\eta_H$ is a Poisson process of intensity $\lambda\1_H(x)\,dx$. More generally, for a finite measure $\mu$
on $\R^d$ that is absolutely continuous with respect to Lebesgue measure and has bounded support,
$\Pp^{F,\mu}$ is the law of $\omega=F\cup\eta$ with $\eta$ a Poisson process of intensity measure $\mu$.
The points of $F$ are fixed; they play the role of bits fixed to be open.

\paragraph{Standard facts.} We use the following properties of Poisson processes.
\begin{itemize}
\item[(S1)] \emph{Independence.} For pairwise disjoint Borel sets $G_1,G_2,\dots$ the restrictions
$\eta_{G_i}$ are independent Poisson processes.
\item[(S2)] \emph{Harris--FKG.} Let $\eta$ be a Poisson process with locally finite intensity measure, and
let $f,g$ be bounded measurable functions of $\eta$ that are both increasing ($\omega\subset\omega'$ implies
$f(\omega)\le f(\omega')$). Then $\E[fg]\ge\E[f]\E[g]$. Hence $\Pp(A\cap B)\le\Pp(A)\Pp(B)$ for $A$ increasing
and $B$ decreasing, and $\Pp(\bigcap_iB_i)\ge\prod_i\Pp(B_i)$ for finitely many decreasing events.
\item[(S3)] \emph{Continuity in the intensity.} If $G$ is bounded and $A\in\sigma(\eta_G)$, then
$\lambda\mapsto\Pp_\lambda(A)$ is continuous on $[0,\infty)$: indeed
$\Pp_\lambda(A)=\sum_{n\ge0}e^{-\lambda|G|}\frac{(\lambda|G|)^n}{n!}\pi_n(A)$, where $\pi_n(A)\in[0,1]$ is the
probability of $A$ when $\eta_G$ consists of $n$ independent uniform points of $G$, and the series converges
locally uniformly.
\item[(S4)] \emph{$0$--$1$ law.} $\Pp_\lambda(\Perc)\in\{0,1\}$.
\item[(S5)] \emph{Symmetry.} $\Pp_\lambda$ is invariant under translations and under signed permutations of
the coordinates; these maps preserve both norms, hence $\cG$.
\end{itemize}
(S1) is the definition of a Poisson process. (S2) is the Poisson form of Harris's
inequality~\cite{Harris1960}; see~\cite[Theorem~20.4]{LastPenrose2017}, and~\cite[\S2]{DuminilCopinRaoufiTassion2020} for the marked
processes of Section~\ref{sec:radii}. We use it only for events determined by the process in a bounded
region, and for these it also follows from Harris's inequality for independent Poisson counts on the
cells of a dyadic grid, by martingale convergence. For (S4): adding finitely many points cannot destroy
an infinite component, and removing finitely many vertices from a locally finite graph splits an
infinite component into finitely many pieces, one of which is infinite (every vertex of $\cG(\eta)$ has
finite degree). So $\Perc$ is unchanged by modifying $\eta$ inside $\Lam_n$, for every $n$, and is a tail
event of the independent sequence $(\eta_{\Lam_{k+1}\setminus\Lam_k})_{k\ge0}$; Kolmogorov's $0$--$1$ law
applies. We also use the Mecke formula~\cite[Chapter~4]{LastPenrose2017}, through the first and second
factorial moment measures.

\paragraph{Dense boxes.} Let $n_d=\lceil\sqrt{d+3}\rceil$ and $s=1/n_d$, so that $s\sqrt{d+3}\le1$. For a
positive integer $b$ and $u\in\R^d$, divide $\Lam_b(u)$ into the $(2bn_d)^d$ closed subcubes of side $s$ of
the grid $u+s\Z^d$, and let
\[
\Dense_b(u)=\{\text{every one of these subcubes contains at least one point of }\omega\}.
\]
It is an increasing event determined by $\omega\cap\Lam_b(u)$. The closed subcubes overlap only on their
boundaries, which are Lebesgue-null, so almost surely no point of $\eta$ lies on them; up to a null event,
$\Dense_b(u)$ is the same event for the pairwise disjoint open subcubes, and (S1) gives
\begin{equation}\label{eq:dense-prob}
\Pp_\lambda(\Dense_b(u))=\bigl(1-e^{-\lambda s^d}\bigr)^{(2bn_d)^d},
\end{equation}
which is positive for $\lambda>0$ and nondecreasing in $\lambda$.

\begin{lemma}\label{lem:dense}
On $\Dense_b(u)$, all points of $\omega\cap\Lam_b(u)$ lie in one component of $\cG(\omega\cap\Lam_b(u))$.
\end{lemma}
\begin{proof}
Two points in the same subcube are at distance at most $s\sqrt d\le1$. Two points in subcubes sharing a
$(d-1)$-dimensional face differ by at most $2s$ in one coordinate and by at most $s$ in the others, so
their distance is at most $s\sqrt{d+3}\le1$. The face-adjacency graph of the subcubes is connected and
every subcube is occupied.
\end{proof}

\paragraph{The gluing input.} The following comparison for independent percolation on finite graphs is
the deep input of the proof. In the bond case it is a consequence of the gluing inequality conjectured by
Kozma and Nitzan~\cite[Conjecture~1]{KozmaNitzan2024}, which has since been proved in several
forms~\cite{Leder2026,OpenAIZ3,BlancRenaudie2026,Gouere2026}. We use it in the site form of~\cite{OpenAIZ3},
where it is derived from a joint connection comparison for hypergraphs~\cite[Proposition~2.1]{OpenAIZ3}.
Here ``$x\lr T$'' means that an open path joins $x$ to a vertex of $T$; paths with no edges are allowed,
and for site percolation the single vertex must then be open.

\begin{theorem}[failure comparison~{\cite[Corollary~2.3]{OpenAIZ3}}]\label{thm:failure-graph}
Consider independent bond or site percolation on a finite undirected graph, with arbitrary individual
probabilities in $[0,1]$. For a vertex $o$, vertex sets $A,T$ and $b\in[0,1]$, if $\Pp(a\lr T)\ge1-b$ for
every $a\in A$, then $\Pp(o\lr A,\ o\nlr T)\le b$. In particular, the assertion applies after any
deterministic collection of bits has been fixed.
\end{theorem}

\paragraph{A planar boundary count.} The exploration of Section~\ref{sec:exploration} ends with a Peierls
argument on the coarse lattice $\Z^2$. The dual edge boundary of a set $X\subset\Z^2$ consists of the
dual edges crossing primal edges with exactly one endpoint in $X$.

\begin{lemma}[{\cite[Lemma~3.1]{OpenAIZ3}}]\label{lem:contours}
There are deterministic families $\mathcal C_n$ of simple dual cycles of length $n$, with
$|\mathcal C_n|\le2n3^n$, such that the dual edge boundary of every finite $X\subset\Z^2$ containing $0$
includes a cycle in $\bigcup_{n\ge1}\mathcal C_n$. For each cycle in $\mathcal C_n$, one can fix at least
$n/7$ of its crossed primal edges with pairwise disjoint endpoints.
\end{lemma}
\begin{proof}
Each dual vertex has even degree in the dual boundary of $X$, so the boundary decomposes into
edge-disjoint simple cycles. Along the positive horizontal ray from $0$ the number of boundary crossings is
odd, so some cycle of the decomposition crosses it an odd number of times; a closed cycle crosses the
whole horizontal line an even number of times, so this cycle also crosses the negative ray. If its length
is $n$, some positive crossing has horizontal coordinate $t+\frac12$ with $0\le t<n$. Let $\mathcal C_n$ be
the set of simple cycles of length $n$ with such an anchored crossing and an odd number of positive
crossings: there are at most $n$ anchors, two orientations and $3^n$ non-backtracking continuations.
Finally select crossed primal edges greedily, discarding those incident to an endpoint of a selected
edge; each selection discards at most seven edges, since primal degrees are four.
\end{proof}

\section{The failure comparison for Poisson processes}\label{sec:gluing}

Theorem~\ref{thm:failure-graph} concerns finitely many independent bits. We need it for a Poisson
process with finitely many fixed points, and we obtain it by discretizing a bounded region.

\begin{lemma}\label{lem:gluing}
Let $F\subset\R^d$ be finite, let $\mu$ be a finite measure on $\R^d$, absolutely continuous with respect
to Lebesgue measure, with bounded support, and let $\omega=F\cup\eta$ under $\Pp=\Pp^{F,\mu}$. Let $o\in F$,
$A\subset F$, $T\subset\R^d$ Borel and $b\in[0,1]$. If $\Pp(a\lr T)\ge1-b$ for every $a\in A$, then
\[
\Pp(o\lr A,\ o\nlr T)\le b.
\]
\end{lemma}

\begin{proof}
Let $S$ be a bounded Borel set with $\mu(\R^d\setminus S)=0$, and let $\varepsilon\in(0,\frac14)$.

\emph{Cells.} Intersect $S\cap T$ and $S\setminus T$ with the cubes of a grid of mesh $\varepsilon/\sqrt d$.
This partitions $S$ into finitely many nonempty Borel cells $Q_1,\dots,Q_N$, each of diameter at most
$\varepsilon$ and each contained in $T$ or disjoint from $T$. Pick $c_i\in Q_i$.

\emph{The finite site model $G_\varepsilon$.} Its vertex set is $F\sqcup\{1,\dots,N\}$. Its edges are
$f\sim f'$ if $0<|f-f'|\le1$; $f\sim i$ if $|f-c_i|\le1$; and $i\sim i'$ ($i\ne i'$) if $|c_i-c_{i'}|\le1$.
Every $f\in F$ is open with probability $1$, and cell $i$ is open if $\eta(Q_i)\ge1$. By (S1) these bits are
independent, with probabilities $1-e^{-\mu(Q_i)}\in[0,1]$. Put $T_\varepsilon=(F\cap T)\cup\{i:Q_i\subset T\}$;
$o$ and $A$ are vertices of $G_\varepsilon$.

\emph{Good event.} Let $\Omega_\varepsilon$ be the event that (i) $\eta(Q_i)\le1$ for all $i$, (ii) no pair of
distinct points $x,y\in\eta$ has $\bigl||x-y|-1\bigr|\le2\varepsilon$, and (iii) no $x\in\eta$, $f\in F$ have
$\bigl||x-f|-1\bigr|\le\varepsilon$. On $\Omega_\varepsilon$, map each $x\in\eta$ to the index $i(x)$ of its cell
(injective by (i)) and each $f\in F$ to itself. This is a bijection from $\omega$ onto the set of open
vertices of $G_\varepsilon$. It preserves adjacency: for $x,y\in\eta$,
$\bigl||c_{i(x)}-c_{i(y)}|-|x-y|\bigr|\le2\varepsilon$, so by (ii) $|x-y|\le1$ if and only if
$|c_{i(x)}-c_{i(y)}|\le1$; for $x\in\eta$ and $f\in F$ use (iii) in the same way; pairs in $F$ have the same
adjacency by definition. It also preserves membership in $T$, since $x\in T$ if and only if
$Q_{i(x)}\subset T$. Hence, on $\Omega_\varepsilon$, each of the events $\{a\lr T\}$ ($a\in A$), $\{o\lr A\}$
and $\{o\lr T\}$ coincides with the corresponding event $\{a\lr T_\varepsilon\}$, $\{o\lr A\}$,
$\{o\lr T_\varepsilon\}$ for site percolation on $G_\varepsilon$.

\emph{The good event is likely.} By Markov's inequality and the Mecke formula,
\[
\Pp(\Omega_\varepsilon^c)\le\sum_i\frac{\mu(Q_i)^2}{2}
+(\mu\otimes\mu)\bigl\{(x,y):\bigl||x-y|-1\bigr|\le2\varepsilon\bigr\}
+\sum_{f\in F}\mu\bigl\{x:\bigl||x-f|-1\bigr|\le\varepsilon\bigr\}=:e(\varepsilon).
\]
The first sum is at most $\mu(\R^d)\max_i\mu(Q_i)/2$, and $\max_i\mu(Q_i)\to0$ as $\varepsilon\to0$, because the
cells have Lebesgue measure at most $\varepsilon^d$ and $\mu$ is finite and absolutely continuous. The other
two terms decrease, as $\varepsilon\downarrow0$, to $(\mu\otimes\mu)\{|x-y|=1\}$ and
$\sum_f\mu\{|x-f|=1\}$, which vanish because spheres are Lebesgue-null and $\mu$ is absolutely continuous
(by Fubini for the first). So $e(\varepsilon)\to0$.

\emph{Conclusion.} For every $a\in A$,
$\Pp_{G_\varepsilon}(a\lr T_\varepsilon)\ge\Pp(a\lr T)-e(\varepsilon)\ge1-\min(1,b+e(\varepsilon))$.
Theorem~\ref{thm:failure-graph} (site case, probabilities in $[0,1]$) gives
$\Pp_{G_\varepsilon}(o\lr A,\ o\nlr T_\varepsilon)\le b+e(\varepsilon)$, so
$\Pp(o\lr A,\ o\nlr T)\le b+2e(\varepsilon)$. Let $\varepsilon\to0$.
\end{proof}

Only a bounded region with finitely many fixed points is discretized, so no critical point has to be
matched, and $T$ can be an arbitrary Borel set because the cells are adapted to it. The lemma rests on the
fact that each Poisson point acts as a single site; Example~\ref{ex:shared} shows that monotonicity and
positive association alone do not suffice.

\section{Outer orthant slabs and the core proposition}\label{sec:slabs}

\subsection{Outer orthant slabs}

Let $\cO$ be the set of triples $\fo=(i,\sigma,\varepsilon)$ with $i\in\{1,\dots,d\}$, $\sigma\in\{\pm1\}$ and
$\varepsilon\in\{\pm1\}^{\{1,\dots,d\}\setminus\{i\}}$, so that $|\cO|=d\,2^d=\kappa_d$. For $u\in\R^d$, $\ell>0$ and
$\fo=(i,\sigma,\varepsilon)\in\cO$, the \emph{outer orthant slab} is
\[
F^+_\fo(u,\ell)=\bigl\{u+x:\ \ell<\sigma x_i\le\ell+1,\ 0\le\varepsilon_jx_j\le\ell+1\text{ for all }j\ne i\bigr\}.
\]
These slabs replace the quarter-faces of~\cite{KozmaNitzan2024,OpenAIZ3}. Two facts are immediate:
\begin{equation}\label{eq:shell}
\Lam_{\ell+1}(u)\setminus\Lam_\ell(u)=\bigcup_{\fo\in\cO}F^+_\fo(u,\ell),
\end{equation}
since for $\ell<|x|_\infty\le\ell+1$ one can take $i$ with $|x_i|>\ell$, $\sigma=\operatorname{sign}x_i$ and
$\varepsilon_j=\operatorname{sign}x_j$ (either sign if $x_j=0$); and the signed coordinate permutations fixing
$u$ act transitively on $\{F^+_\fo(u,\ell)\}_{\fo\in\cO}$ and preserve every $\Lam_b(u)$.

For a positive integer $m$, a real $\ell\ge m$, $u\in\R^d$ and $\fo\in\cO$, let $E^{m,\ell}_\fo(u)$ be the event
that there are $k\ge1$ and points $x_0,\dots,x_k\in\omega$ with
\[
x_0\in\Lam_m(u),\qquad x_1,\dots,x_{k-1}\in\Lam_\ell(u),\qquad x_k\in F^+_\fo(u,\ell),\qquad
|x_t-x_{t-1}|\le1\ (1\le t\le k).
\]
It is increasing and determined by $\omega\cap\Lam_{\ell+1}(u)$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[scale=0.95, >={Stealth[length=1.6mm]}]
  \fill[black!10] (-2.5,-2.5) rectangle (2.5,2.5);
  \fill[white] (-2,-2) rectangle (2,2);
  \fill[black!35] (2,0) rectangle (2.5,2.5);
  \draw[line width=0.6pt] (-2,-2) rectangle (2,2);
  \draw[black!50, dashed] (-2.5,-2.5) rectangle (2.5,2.5);
  \draw[line width=0.6pt, fill=black!20] (-0.4,-0.4) rectangle (0.4,0.4);
  \node at (0,-0.65) {\small $\Lambda_m(u)$};
  \foreach \p in {(0.15,0.1),(0.55,0.35),(0.95,0.25),(1.25,0.62),(1.62,0.8),(1.93,1.12),(2.3,1.3)}{\fill \p circle (1.3pt);}
  \draw[line width=0.7pt] (0.15,0.1) -- (0.55,0.35) -- (0.95,0.25) -- (1.25,0.62) -- (1.62,0.8) -- (1.93,1.12) -- (2.3,1.3);
  \node[anchor=west] at (2.65,1.45) {\small first point outside $\Lambda_\ell(u)$};
  \draw[->, black!70] (2.62,1.45) -- (2.38,1.33);
  \node[anchor=west] at (2.65,0.45) {\small $F^+_{\mathfrak o}(u,\ell)$, an outer orthant slab};
  \draw[->, black!70] (2.62,0.45) -- (2.3,0.6);
  \node[anchor=north west] at (-1.95,1.95) {\small $\Lambda_\ell(u)$};
  \draw[decorate, decoration={brace, amplitude=3pt}] (2,-2.6) -- (2.5,-2.6) node[midway, below=2pt] {};
  \node at (2.25,-2.95) {\small $1$};
  \node[anchor=south west, black!60] at (2.5,2.5) {\small $\Lambda_{\ell+1}(u)$};
\end{tikzpicture}
\caption{Lemma~\ref{lem:exit} in a planar cross-section. Consecutive points of a path are at distance at
most~$1$, so the first point outside $\Lambda_\ell(u)$ lies in the shell $\Lambda_{\ell+1}(u)\setminus\Lambda_\ell(u)$
(light grey), which the $\kappa_d$ outer orthant slabs cover; one slab is shown in dark grey. The thickness of the
shell is exaggerated.}
\label{fig:slabs}
\end{figure}

\begin{lemma}[exits]\label{lem:exit}
Let $m$ be a positive integer, $\ell\ge m$ and $u\in\R^d$. If $x_0,\dots,x_k$ is a path in $\cG(\omega)$ with
$x_0\in\Lam_m(u)$ and $x_k\notin\Lam_\ell(u)$, then $E^{m,\ell}_\fo(u)$ occurs for some $\fo\in\cO$. In
particular, if some point of $\omega\cap\Lam_m(u)$ lies in an infinite component of $\cG(\omega)$, then
$\bigcup_{\fo}E^{m,\ell}_\fo(u)$ occurs.
\end{lemma}
\begin{proof}
Let $t=\min\{s:x_s\notin\Lam_\ell(u)\}$; then $t\ge1$, because $x_0\in\Lam_m(u)\subset\Lam_\ell(u)$, and
$x_1,\dots,x_{t-1}\in\Lam_\ell(u)$. Since $|x_t-x_{t-1}|_\infty\le|x_t-x_{t-1}|\le1$, the point $x_t$ lies in
$\Lam_{\ell+1}(u)\setminus\Lam_\ell(u)$, hence in some $F^+_\fo(u,\ell)$ by~\eqref{eq:shell}, and $x_0,\dots,x_t$
witnesses $E^{m,\ell}_\fo(u)$. An infinite component contains a point outside the bounded set $\Lam_\ell(u)$,
joined to $x_0$ by a path.
\end{proof}

This is the only point of Sections~\ref{sec:slabs}--\ref{sec:exploration} where the slab events meet the
geometry of paths: a path cannot jump over a layer of thickness $1$.

\begin{lemma}[from one joint bound to every slab]\label{lem:sqrt}
Let $\lambda>0$, let $m$ be a positive integer, $\ell\ge m$ and $\gamma\in(0,1)$. If
$\Pp_\lambda\bigl(\bigcap_{\fo\in\cO}E^{m,\ell}_\fo(0)^c\bigr)<(\gamma/2)^{\kappa_d}$, then
$\Pp_\lambda(E^{m,\ell}_\fo(u))>1-\gamma/2$ for all $u\in\R^d$ and all $\fo\in\cO$.
\end{lemma}
\begin{proof}
By (S5) and the transitivity of the signed coordinate permutations on the slabs, the $\kappa_d$ events
$E^{m,\ell}_\fo(0)$ have a common probability $1-a$. Their complements are decreasing, so (S2) gives
$a^{\kappa_d}\le\Pp_\lambda(\bigcap_\fo E^{m,\ell}_\fo(0)^c)<(\gamma/2)^{\kappa_d}$, that is, $a<\gamma/2$.
Translation invariance gives all $u$.
\end{proof}

\begin{lemma}[lowering the intensity]\label{lem:lower}
Let $\lambda>0$, $\gamma\in(0,1)$, and let $m,r$ be positive integers with $2r\ge m$. If
$\Pp_\lambda(E^{m,\ell}_\fo(0))>1-\gamma/2$ for $\ell\in\{2r,10r-1\}$ and all $\fo\in\cO$, then there is
$q\in(\lambda/2,\lambda)$ such that $\Pp_q(E^{m,\ell}_\fo(u))>1-\gamma$ for $\ell\in\{2r,10r-1\}$, all $u\in\R^d$
and all $\fo\in\cO$.
\end{lemma}
\begin{proof}
The $2\kappa_d$ events $E^{m,\ell}_\fo(0)$ are determined by $\eta\cap\Lam_{\ell+1}$, so by (S3) their
probabilities are continuous in the intensity. They exceed $1-\gamma/2$ at $\lambda$, hence exceed $1-\gamma$
at some $q\in(\lambda/2,\lambda)$. Translation invariance gives all $u$.
\end{proof}

\subsection{The core proposition}\label{sec:core}

Let $\lambda>0$. We say that constants $f,\delta,\beta,\tau,\gamma\in(0,1)$, positive integers $m,R,r$, a real
$\cL>0$ and an intensity $q$ satisfy the \emph{standing assumptions at $\lambda$} if:
\begin{itemize}
\item[(H1)] $f<\frac12$ and $\sum_{n\ge1}2n\,3^n(2f)^{n/7}<1$;
\item[(H2)] $\delta+4(d+10)\beta/\delta<f$, $\ \tau<\beta/4$, $\ 2\gamma/\tau<\beta/4$ and $4\gamma<\delta$;
\item[(H3)] with $c_0(\lambda)=(1-e^{-(\lambda/2)s^d})^{(2mn_d)^d}$, $V=(2m)^d$ and
$\mu_0(\lambda)=c_0(\lambda)(1-e^{-(\lambda/2)V})\cL/(4^dV)$:
\[
4/\mu_0(\lambda)<\beta/4,\qquad R>m,\qquad e^{\lambda\cL}/(R-m)<\beta/4,\qquad r>100(d+10)(R+1);
\]
\item[(H4)] $q\in(\lambda/2,\lambda)$, and $\Pp_q(E^{m,\ell}_\fo(u))>1-\gamma$ for $\ell\in\{2r,10r-1\}$, all
$u\in\R^d$ and all $\fo\in\cO$.
\end{itemize}
The roles of the constants are as follows: $f$ bounds the probability that a coarse cube is bad, $\delta$
is the promise kept for pending cubes, $\beta$ bounds the failure of one extension, $\tau$ is the quality
threshold for relays, and $\gamma$ bounds the failure of a slab estimate; $m$ is the seed scale, $\cL$ a
volume threshold, $R$ the number of layers and $r$ the coarse scale. (H3) implies $2r>m$, so the slab events
in (H4) are defined. Since $\lambda/2<q<\lambda$, \eqref{eq:dense-prob} and the concavity of
$w\mapsto1-e^{-qw}$ give
\begin{equation}\label{eq:monotone}
\Pp_q(\Dense_m(u))\ge c_0(\lambda),\qquad
1-e^{-qw}\ge\frac wV\bigl(1-e^{-qV}\bigr)\ge\frac wV\bigl(1-e^{-(\lambda/2)V}\bigr)\quad(0\le w\le V),
\end{equation}
and $e^{q\cL}\le e^{\lambda\cL}$. These are the only ways in which $\lambda$ enters
Sections~\ref{sec:extension} and~\ref{sec:exploration}.

\begin{proposition}\label{prop:core}
Let $d\ge2$ and $\lambda>0$, and assume the standing assumptions at $\lambda$. Then $\Pp_q(\Perc)>0$.
\end{proposition}

Sections~\ref{sec:extension} and~\ref{sec:exploration} prove Proposition~\ref{prop:core}; the constants
are fixed throughout. In Section~\ref{sec:proofA} we apply it at $\lambda=\lambda_c$, where it contradicts the
definition of $\lambda_c$, and in Section~\ref{sec:rate} at a general $\lambda$, where it gives a finite-size
criterion. For $\lambda=\lambda_c$ the proposition is the continuum form of~\cite[\S\S4--6]{OpenAIZ3}; the
observation that this part of the argument works at any $\lambda$ at which the slab estimates hold is made
for the lattice in~\cite{PeiRate}.

\section{The extension estimate}\label{sec:extension}

This section and the next prove Proposition~\ref{prop:core}; we assume the standing assumptions at
$\lambda$ throughout. The extension lemma is the heart of the argument. The layer construction goes back to
Grimmett and Marstrand~\cite{GrimmettMarstrand1990}; we follow~\cite[Lemma~4.1]{OpenAIZ3}, which
adapts~\cite[Lemma~10]{KozmaNitzan2024}, and indicate the changes before each step.

\begin{lemma}[extension]\label{lem:extension}
Let $(F,H)$ be an environment and $\Pp=\Pp^{F,H}_q$. Let $D\subset H$ be a box with $F\cap D=\varnothing$, let
$o\in F$, and let $T\subset\R^d$ be Borel. Let $B$ be a box with $B^{(R)}\subset D$. Suppose that for every
$u\in B^{(R)}$ there are $\ell\in\{2r,10r-1\}$ and $\fo\in\cO$ with $\Lam_{\ell+1}(u)\subset D$ and
$F^+_\fo(u,\ell)\subset T$. Then
\[
\Pp(o\lr B,\ o\nlr T)<\beta.
\]
\end{lemma}

Here $o\notin D$ automatically, and $o\lr B$ means that the component of $o$ in $\cG(\omega)$ contains a point of
$\omega\cap B$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[scale=0.9, >={Stealth[length=1.6mm]}]
  \draw[line width=0.7pt] (-2.9,-2.0) rectangle (2.9,2.0);
  \node[anchor=north east] at (2.9,2.0) {\small $C=B^{(j)}$};
  \draw[line width=0.6pt, fill=black!25] (-0.8,-0.5) rectangle (0.8,0.5);
  \node at (0,0) {\small $B$};
  \begin{scope}
    \clip (-2.9,-2.0) rectangle (2.9,2.0);
    \fill[black!45] (-3.25,0.8) circle (0.7);
    \fill[black!45] (-3.3,-1.3) circle (0.7);
    \fill[black!45] (-3.6,0.45) circle (0.7);
  \end{scope}
  \foreach \p in {(-6.0,0.4),(-5.4,0.85),(-4.8,0.4),(-4.2,0.75),(-3.6,0.45),(-3.25,0.8),(-4.3,-0.3),(-3.75,-0.85),(-3.3,-1.3),(-5.6,1.5)}{\fill \p circle (1.3pt);}
  \draw[line width=0.7pt] (-6.0,0.4) -- (-5.4,0.85) -- (-4.8,0.4) -- (-4.2,0.75) -- (-3.6,0.45) -- (-3.25,0.8);
  \draw[line width=0.7pt] (-4.8,0.4) -- (-4.3,-0.3) -- (-3.75,-0.85) -- (-3.3,-1.3);
  \draw[line width=0.7pt] (-5.4,0.85) -- (-5.6,1.5);
  \node[anchor=east] at (-6.1,0.4) {\small $o$};
  \node[anchor=south] at (-5.6,1.55) {\small $\mathcal K$};
  \draw[line width=0.5pt, dashed] (-2.9,0.35) rectangle (-2.0,1.25);
  \draw[line width=0.5pt, dashed] (-2.9,-1.75) rectangle (-2.0,-0.85);
  \fill (-2.75,0.85) circle (1.3pt);
  \fill (-2.45,0.8) circle (1.1pt);
  \draw[line width=0.5pt] (-3.25,0.8) -- (-2.75,0.85);
  \node[anchor=south west, inner sep=1pt] at (-2.42,0.86) {\scriptsize $x_a$};
  \node[anchor=west, align=left] at (3.2,1.35) {\small entrance region $W$: points of $C$\\ \small within distance $1$ of $\mathcal K$};
  \draw[->, black!60] (3.15,1.35) -- (-2.7,1.2);
  \node[anchor=west, align=left] at (3.2,-0.6) {\small seed boxes $U_a$ meeting $W$;\\ \small a dense one gives a relay $x_a$};
  \draw[->, black!60] (3.15,-0.6) -- (-2.0,-1.3);
\end{tikzpicture}
\caption{Lemma~\ref{lem:extension} in a planar cross-section. The cluster $\mathcal K$ of $o$ built from the
points outside $C=B^{(j)}$ determines the entrance region $W$ (dark grey), the set of points of $C$ within
distance $1$ of $\mathcal K$. Given the configuration outside $C$, the probability that $W$ contains no point is
exactly $e^{-q|W|}$; since a path cannot jump over a layer of thickness $1$, these blocking events are disjoint
for different layers, so a layer with $|W|$ large can be chosen. Seed boxes $U_a$ from a fixed family cover $C$;
a dense box that contains a point of $W$ gives a relay $x_a$ connected to $o$.}
\label{fig:extension}
\end{figure}

\begin{proof}
Throughout, $\omega=F\cup\eta_H$, and $\omega\cap D=\eta_D$ is a Poisson process of intensity $q$ on $D$.

\emph{Step 1: choosing a layer.} The lattice proof chooses a layer at which the cluster of $o$ has many
entrance edges; we use the volume of the entrance region instead. For an integer $j$ with $m\le j<R$ put
$C_j=B^{(j)}\subset D$, $\xi_j=\omega\cap C_j=\eta_{C_j}$ and $\zeta_j=\omega\setminus C_j=F\cup\eta_{H\setminus C_j}$.
By (S1), $\xi_j$ and $\zeta_j$ are independent. Let $\cK_j$ be the (finite) vertex set of the component of $o$ in
$\cG(\zeta_j)$, and let
\[
W_j=\{y\in C_j:\dist(y,\cK_j)\le1\},
\]
a closed set determined by $\zeta_j$.
\begin{itemize}
\item[(a)] $\{o\lr B\}\subset\{\xi_j(W_j)\ge1\}$. Take a path $o=x_0,\dots,x_k$ in $\cG(\omega)$ with $x_k\in B\subset C_j$
and let $x_t$ be its first point in $C_j$; $t\ge1$ because $o\notin C_j$. Then $x_0,\dots,x_{t-1}\in\cK_j$, so
$x_t\in W_j$, and $x_t\in\xi_j$.
\item[(b)] Since $\xi_j$ is independent of $\zeta_j$, $\Pp(\xi_j(W_j)=0\mid\zeta_j)=e^{-q|W_j|}$. In particular
$\xi_j(W_j)=0$ almost surely on $\{|W_j|=0\}$, so by (a), $\{o\lr B\}\subset\{|W_j|>0\}$ up to a null set.
\item[(c)] The events $\Bl_j=\{0<|W_j|<\cL\}\cap\{\xi_j(W_j)=0\}$, $m\le j<R$, are pairwise disjoint. Suppose
$\Bl_j$ holds and $i<j$. No point of $\xi_j$ is within distance $1$ of $\cK_j$, so the component of $o$ in
$\cG(\omega)$ is $\cK_j$, which lies outside $C_j$. Hence $\cK_i\subset\cK_j\subset\R^d\setminus B^{(j)}$. A point
outside $B^{(j)}$ is at sup-distance greater than $j-i\ge1$, hence at Euclidean distance greater than $1$,
from $B^{(i)}=C_i$. So $W_i=\varnothing$ and $\Bl_i$ fails.
\end{itemize}
By (b), $\Pp(\Bl_j)\ge e^{-q\cL}\Pp(0<|W_j|<\cL)$. Summing over $j$ and using (c),
$\sum_{j=m}^{R-1}\Pp(0<|W_j|<\cL)\le e^{q\cL}\le e^{\lambda\cL}$. We fix a deterministic $j\in\{m,\dots,R-1\}$ with
\begin{equation}\label{eq:layer}
\Pp(o\lr B,\ |W_j|<\cL)\le\Pp(0<|W_j|<\cL)\le\frac{e^{\lambda\cL}}{R-m}<\frac\beta4,
\end{equation}
by (H3). From now on $C=C_j=\prod_h[\mathrm{lo}_h,\mathrm{hi}_h]$, $\xi=\xi_j$, $\zeta=\zeta_j$, $\cK=\cK_j$ and
$W=W_j$. Note that $\mathrm{hi}_h-\mathrm{lo}_h\ge2j\ge2m$.

\emph{Step 2: a deterministic family of candidate seed boxes.} In the lattice proof the seeds are attached to
selected entrance points; here they come from a fixed family of boxes covering $C$, and only the choice of a
colour class depends on $\zeta$. Let $\cA$ be the finite set of $a\in2m\Z^d$ with $\Lam_m(a)\cap C\ne\varnothing$. For
$a\in\cA$ let $v(a)$ be obtained by clamping each coordinate $a_h$ to $[\mathrm{lo}_h+m,\mathrm{hi}_h-m]$, and put
$U_a=\Lam_m(v(a))\subset C$.
\begin{itemize}
\item[(d)] $\Lam_m(a)\cap C\subset U_a$, hence $\bigcup_{a\in\cA}U_a=C$. Coordinatewise: if $a_h<\mathrm{lo}_h+m$ then
$v(a)_h=\mathrm{lo}_h+m$ and $[a_h-m,a_h+m]\cap[\mathrm{lo}_h,\mathrm{hi}_h]\subset[\mathrm{lo}_h,\mathrm{lo}_h+2m]$;
symmetrically at the other end; otherwise $v(a)_h=a_h$.
\item[(e)] If $a\ne a'$ in $\cA$ and $(a-a')/(2m)\in4\Z^d$, then $U_a\cap U_{a'}=\varnothing$. Indeed some coordinate has
$|a_h-a'_h|\ge8m$. As $a_h,a'_h\in[\mathrm{lo}_h-m,\mathrm{hi}_h+m]$ and the clamping interval is
$[\mathrm{lo}_h+m,\mathrm{hi}_h-m]$, clamping moves each by at most $2m$, so $|v(a)_h-v(a')_h|\ge8m-4m>2m$.
\end{itemize}
So $\cA$ splits into $4^d$ classes $\cA_\kappa$, $\kappa\in(\Z/4\Z)^d$, each consisting of pairwise disjoint boxes,
and $\sum_\kappa\sum_{a\in\cA_\kappa}|W'\cap U_a|\ge|W'|$ for every Borel $W'\subset C$. Also $v(a)\in C\subset B^{(R)}$,
so the hypothesis of the lemma applies at $u=v(a)$: we fix $\ell_a\in\{2r,10r-1\}$ and $\fo_a\in\cO$ with
$\Lam_{\ell_a+1}(v(a))\subset D$ and $F^+_{\fo_a}(v(a),\ell_a)\subset T$, and put $E_a=E^{m,\ell_a}_{\fo_a}(v(a))$. This
is an increasing event of $\eta_D$, and $\Pp(E_a)>1-\gamma$ by (H4).

\emph{Step 3: relays and their quality.} Let $O_a=\Dense_m(v(a))$, an increasing event of $\xi$ with
$\Pp(O_a)\ge c_0(\lambda)$ by~\eqref{eq:monotone}. On $O_a$ let $x_a$ be the point of $\xi\cap U_a$ closest to $v(a)$
(ties broken lexicographically). A relay must be a point of the configuration, so that
Lemma~\ref{lem:gluing} applies to it; in the lattice proof it is the centre of the seed. Let
\[
g_a(\xi)=\Pp(x_a\lr T\mid\xi)=\int\1\{x_a\lr T\text{ in }\cG(\xi\cup\zeta')\}\,\Pp(d\zeta'),
\]
the integral being over an independent copy $\zeta'$ of $\zeta$, and define the finite random set
\[
A_\xi=\{x_a:\ a\in\cA,\ \xi\in O_a,\ g_a(\xi)>1-\tau\}\subset\xi,
\]
which is a function of $\xi$ alone.

\begin{claim}\label{cl:quality}
Let $a\in\cA$ and let $\Upsilon$ be an increasing event of $\xi$ with $\Upsilon\subset O_a$. Then
$\Pp(\Upsilon\cap\{g_a\le1-\tau\})\le(\gamma/\tau)\Pp(\Upsilon)$.
\end{claim}

\noindent\emph{Proof of the claim.} On $\Upsilon\cap E_a$, with $E_a$ evaluated on $\xi\cup\zeta'$, the event $O_a$
holds, so by Lemma~\ref{lem:dense} all points of $\xi\cap U_a$ lie in one component. The path $x_0,\dots,x_k$ given
by $E_a$ starts at $x_0\in\omega\cap\Lam_m(v(a))=\xi\cap U_a$ and ends at $x_k\in F^+_{\fo_a}(v(a),\ell_a)\subset T$.
Hence $x_a\lr x_0\lr x_k$ and $x_a\lr T$. The point $x_a$ itself is not monotone in $\xi$, but only this inclusion
is needed. Therefore
\begin{align*}
\tau\,\Pp(\Upsilon\cap\{g_a\le1-\tau\})&\le\E\bigl[\1_\Upsilon(\xi)(1-g_a(\xi))\bigr]
=\Pp\bigl(\xi\in\Upsilon,\ x_a\nlr T\text{ in }\cG(\xi\cup\zeta')\bigr)\\
&\le\Pp(\Upsilon\cap E_a^c)\le\Pp(\Upsilon)\Pp(E_a^c)<\gamma\,\Pp(\Upsilon).
\end{align*}
The next-to-last inequality is (S2) for the Poisson process $\eta_D=\xi\cup(\zeta'\cap D)$ (recall
$F\cap D=\varnothing$), of which $\Upsilon$ is an increasing and $E_a^c$ a decreasing event. \hfill$\lozenge$

In the lattice proof the success of a seed adds an independent bit to the seed event; here the success event
below is itself an event of $\xi$, correlated with $g_a$, and Claim~\ref{cl:quality} is what replaces
independence.

\emph{Step 4: many entrances give a good relay.} Condition on $\zeta$, on the event $|W|\ge\cL$. Choose, by a
fixed measurable rule, a class $\cA^*=\cA_\kappa(\zeta)$ with $\sum_{a\in\cA^*}w_a\ge|W|/4^d\ge\cL/4^d$, where
$w_a=|W\cap U_a|\le V$. For $a\in\cA^*$ define
\[
\Succ_a=O_a\cap\{\xi(W\cap U_a)\ge1\}.
\]
Given $\zeta$, this is an increasing event of $\xi\cap U_a$, contained in $O_a$.
\begin{itemize}
\item[(f)] On $\Succ_a$, $o\lr x_a$: take $z\in\xi\cap W\cap U_a$; it is within distance $1$ of some point of $\cK$, so
$o\lr z$, and $z\lr x_a$ by Lemma~\ref{lem:dense}.
\item[(g)] $p_a=\Pp(\Succ_a\mid\zeta)\ge\Pp(O_a)(1-e^{-qw_a})\ge c_0(\lambda)(1-e^{-(\lambda/2)V})w_a/V$, by (S2)
and~\eqref{eq:monotone}. Hence $\mu=\sum_{a\in\cA^*}p_a\ge\mu_0(\lambda)$.
\end{itemize}
Let $S=\sum_{a\in\cA^*}\1_{\Succ_a}$. Given $\zeta$ the summands are independent, by (S1), since the boxes $U_a$,
$a\in\cA^*$, are disjoint. So $\operatorname{Var}(S\mid\zeta)\le\mu$, and by Chebyshev's inequality and (H3),
\begin{equation}\label{eq:chebyshev}
\Pp(S<\mu/2\mid\zeta)\le4/\mu\le4/\mu_0(\lambda)<\beta/4.
\end{equation}
Let $Z=\sum_{a\in\cA^*}\1_{\Succ_a\cap\{g_a\le1-\tau\}}$. For fixed $\zeta$, Claim~\ref{cl:quality} with
$\Upsilon=\Succ_a$ (the law of $\xi$ is unchanged, since $\xi$ is independent of $\zeta$) gives
$\E[Z\mid\zeta]\le(\gamma/\tau)\mu$, hence, by (H2),
\begin{equation}\label{eq:markov}
\Pp(Z\ge\mu/2\mid\zeta)\le2\gamma/\tau<\beta/4.
\end{equation}
If $S\ge\mu/2$ and $Z<\mu/2$, then $S>Z$, so some $a\in\cA^*$ has $\Succ_a$ and $g_a>1-\tau$; then $x_a\in A_\xi$ and
$o\lr x_a$ by (f). Integrating over $\zeta$ and adding~\eqref{eq:layer},
\begin{equation}\label{eq:to-relay}
\Pp(o\lr B,\ o\nlr A_\xi)\le\frac{e^{\lambda\cL}}{R-m}+\frac4{\mu_0(\lambda)}+\frac{2\gamma}\tau<\frac{3\beta}4.
\end{equation}

\emph{Step 5: from the relays to the target.} Condition on $\xi$. Then $A_\xi$ is a fixed finite subset of the
fixed point set $F\cup\xi$, and the rest of the configuration is a Poisson process of intensity $q\1_{H\setminus C}$:
the conditional law is $\Pp^{F\cup\xi,H\setminus C}_q$. For every $x_a\in A_\xi$,
$\Pp(x_a\lr T\mid\xi)=g_a(\xi)>1-\tau$, because $\zeta$ is independent of $\xi$. Lemma~\ref{lem:gluing}, with fixed
set $F\cup\xi$, $\mu=q\1_{H\setminus C}\,dx$, $A=A_\xi$ and $b=\tau$, gives $\Pp(o\lr A_\xi,\ o\nlr T\mid\xi)\le\tau$.
Integrating, and using $\tau<\beta/4$ and~\eqref{eq:to-relay},
\[
\Pp(o\lr B,\ o\nlr T)\le\Pp(o\lr B,\ o\nlr A_\xi)+\Pp(o\lr A_\xi,\ o\nlr T)<\frac{3\beta}4+\frac\beta4=\beta.\qedhere
\]
\end{proof}

Finite range enters this proof only in (a) and (c): a path cannot jump over a layer of thickness $1$.

\section{Relay and exploration}\label{sec:exploration}

\subsection{Relay between neighbouring coarse cubes}

For $v=(v_1,v_2)\in\Z^2$ put
\[
c_v=20r\,(v_1,v_2,0,\dots,0)\in\R^d,\qquad Q_v=\Lam_{10r}(c_v),\qquad B_v=\Lam_{4r}(c_v).
\]
The cubes $Q_v$ have pairwise disjoint interiors and tile the slab $\R^2\times[-10r,10r]^{d-2}$, and the boxes
$B_v$ are pairwise disjoint. Note that $c_{(0,0)}=0$.

\begin{lemma}[relay]\label{lem:relay}
Let $v,x\in\Z^2$ be nearest neighbours and $D=Q_v\cup Q_x$, a box. Let $(F,H)$ be an environment with
$D\subset H$, $F\cap D=\varnothing$ and $o\in F$, and let $\Pp=\Pp^{F,H}_q$. Then
\[
\Pp(o\lr B_v,\ o\nlr B_x)<(d+10)\beta.
\]
\end{lemma}

The proof, in Appendix~\ref{app:relay}, follows~\cite[Lemmas~11--12]{KozmaNitzan2024}
and~\cite[Lemma~5.1]{OpenAIZ3}: a chain of $d+10$ boxes leads from $B_v$ to inside $B_x$, and each step is an
application of Lemma~\ref{lem:extension}. The first $d$ steps contract the box in one coordinate each and the
last ten translate it by $2r$. Compared with the lattice, there are no interface edges, so the coarse
cubes tile exactly, and the boxes grow by $R+1$ rather than $R$ per step to absorb the slab thickness $1$.

\subsection{Adaptive exploration}

We follow~\cite[\S6]{OpenAIZ3}, after~\cite[(30)--(32)]{KozmaNitzan2024}. Work under $\Pp_q$, and discard the
null event that $\eta$ has a point on the boundary of some $Q_v$. Put $\eta_v=\eta\cap Q_v$ for $v\in\Z^2$. By (S1)
these are independent, and $\eta_v$ is a Poisson process of intensity $q$ on $Q_v$, with law $\Pi_v$. All
connections in this section are inside finite unions of the cubes $Q_v$. In the lattice proof the interface
edges between cubes must be tracked; here there are no interface variables.

\paragraph{Root event.} Let $I=\Dense_{10r}(0)\in\sigma(\eta_{(0,0)})$. On $I$ let $o$ be the point of
$\eta_{(0,0)}$ closest to $0$. For each of the four neighbours $x$ of $(0,0)$ let
\[
b^0_x=\Pp_q\bigl(o\lr B_x\text{ in }Q_{(0,0)}\cup Q_x\mid\eta_{(0,0)}\bigr)=\int\1\{o\lr B_x\text{ in }\cG(\eta_{(0,0)}\cup\eta')\}\,\Pi_x(d\eta'),
\]
and $I'=I\cap\bigcap_{x\sim(0,0)}\{b^0_x>1-\delta\}\in\sigma(\eta_{(0,0)})$. In the lattice proof the root event
opens every bit of the root cube, and the initial promise follows from the quarter-face estimate alone. Here
the slab used to reach $B_x$ lies in the root cube, so the promise is part of the root event.

\begin{lemma}\label{lem:root}
$\Pp_q(I')\ge\Pp_q(I)(1-4\gamma/\delta)>0$.
\end{lemma}
\begin{proof}
Fix a neighbour $x$ of $(0,0)$; let $e=c_x/(20r)$, a signed unit coordinate vector, $c'=c_x-e$, $\ell'=10r-1$,
and $\fo=(i,\sigma,\varepsilon)$ with $\sigma e_i=-e$ and any $\varepsilon$. Then $\Lam_{\ell'}(c')\subset Q_x$ (in
direction $e$ its coordinates run from $10r$ to $30r-2$; transversally from $-(10r-1)$ to $10r-1$),
$\Lam_m(c')\subset B_x$, and $F^+_\fo(c',\ell')\subset Q_{(0,0)}$ (in direction $e$ its coordinates lie in
$[10r-1,10r)$; transversally in $[0,10r]$ up to sign). Let $E=E^{m,\ell'}_\fo(c')$; then $\Pp_q(E)>1-\gamma$ by
(H4). On $I\cap E$ there is a path $x_0,\dots,x_k$ with $x_0\in\eta\cap B_x$, $x_1,\dots,x_{k-1}\in Q_x$ and
$x_k\in\eta_{(0,0)}$, and $x_k\lr o$ in $Q_{(0,0)}$ by Lemma~\ref{lem:dense}; so $o\lr B_x$ in $Q_{(0,0)}\cup Q_x$.
Since $I$ and $E$ are increasing, (S2) gives
\[
\E_q\bigl[\1_I(1-b^0_x)\bigr]=\Pp_q\bigl(I,\ o\nlr B_x\text{ in }Q_{(0,0)}\cup Q_x\bigr)\le\Pp_q(I\cap E^c)\le\Pp_q(I)\Pp_q(E^c)<\gamma\,\Pp_q(I),
\]
and so $\Pp_q(I\cap\{b^0_x\le1-\delta\})<\gamma\Pp_q(I)/\delta$. Sum over the four neighbours and use $4\gamma<\delta$
from (H2); $\Pp_q(I)>0$ by~\eqref{eq:dense-prob}.
\end{proof}

Let $\Pp^*=\Pp_q(\cdot\mid I')$. Since $I'\in\sigma(\eta_{(0,0)})$, under $\Pp^*$ the family $(\eta_v)_{v\ne(0,0)}$ is
still independent, with laws $\Pi_v$, and independent of $\eta_{(0,0)}$.

\paragraph{The exploration.} A deterministic algorithm reads the $\eta_v$ one at a time. It maintains a set of
\emph{visited} vertices, a parent for each visited vertex other than $(0,0)$, a queue of \emph{pending}
vertices, and the labels \emph{good} and \emph{bad} for processed vertices.
\begin{itemize}
\item Step $0$: reveal $\eta_{(0,0)}$. The root $(0,0)$ is good; its four neighbours are visited with parent
$(0,0)$ and queued in a fixed order.
\item Step $t\ge1$: if the queue is empty, stop. Otherwise let $v=v_t$ be the first pending vertex, with parent
chain $(0,0)=u_0,u_1,\dots,u_k=v$, and put $G(v)=Q_{u_0}\cup\dots\cup Q_{u_k}$. Reveal $\eta_v$, and let
$H_v=\{o\lr B_v\text{ in }G(v)\}$. For each neighbour $x$ of $v$ that is not visited, let
\[
b_x=\int\1\{o\lr B_x\text{ in }\cG(\eta_{u_0}\cup\dots\cup\eta_{u_k}\cup\eta')\}\,\Pi_x(d\eta').
\]
Declare $v$ \emph{good} if $H_v$ holds and $b_x>1-\delta$ for every such $x$; these $x$ then become visited with
parent $v$ and join the back of the queue (so that $G(x)=G(v)\cup Q_x$). Otherwise declare $v$ \emph{bad}.
Remove $v$ from the queue.
\end{itemize}
For a visited $x\ne(0,0)$ put $H_x=\{o\lr B_x\text{ in }G(x)\}$, defined once $x$ has a parent. Let $\cF_t$ be the
$\sigma$-field generated by $\eta_{(0,0)}$ and $(v_s,\eta_{v_s})_{1\le s\le t}$; the whole state after step $t$, and
$v_{t+1}$, are $\cF_t$-measurable. Let $\Rev_t=\{(0,0),v_1,\dots,v_t\}$.

\begin{lemma}[freshness]\label{lem:freshness}
Let $t\ge0$, let $S\subset\Z^2\setminus\{(0,0)\}$ be finite and deterministic, let $Y$ be an $\cF_t$-measurable
random element of a measurable space $\mathcal Y$, and let $\Phi(y,(z_w)_{w\in S})$ be bounded and jointly
measurable in $y\in\mathcal Y$ and configurations $z_w$ on $Q_w$. Then, $\Pp^*$-almost surely,
\[
\E^*\bigl[\Phi(Y,(\eta_w)_{w\in S})\1\{S\cap\Rev_t=\varnothing\}\mid\cF_t\bigr]
=\1\{S\cap\Rev_t=\varnothing\}\int\Phi(Y,z)\,\Bigl(\bigotimes_{w\in S}\Pi_w\Bigr)(dz).
\]
\end{lemma}
\begin{proof}
For a deterministic sequence $\mathbf u=(u_1,\dots,u_t)$ avoiding $S$ put
$\mathcal G_{\mathbf u}=\sigma(\eta_{(0,0)},\eta_{u_1},\dots,\eta_{u_t})$. The event $\{(v_1,\dots,v_t)=\mathbf u\}$ lies in
$\mathcal G_{\mathbf u}$, and on it every $\cF_t$-measurable random element ($Y$, and every bounded
$\cF_t$-measurable $\Psi$) agrees with a $\mathcal G_{\mathbf u}$-measurable one; also
$I'\in\sigma(\eta_{(0,0)})\subset\mathcal G_{\mathbf u}$. Under $\Pp_q$, $(\eta_w)_{w\in S}$ is independent of
$\mathcal G_{\mathbf u}$, by (S1), with law $\bigotimes_{w\in S}\Pi_w$. So, by independence and Fubini on
$\{\mathbf v=\mathbf u\}$,
$\E_q[\Phi(Y,(\eta_w)_{w\in S})\Psi\1\{\mathbf v=\mathbf u\}\1_{I'}]=\E_q[(\int\Phi(Y,z)\bigotimes\Pi_w(dz))\Psi\1\{\mathbf v=\mathbf u\}\1_{I'}]$.
Sum over the countably many $\mathbf u$ and divide by $\Pp_q(I')$. Finally $y\mapsto\int\Phi(y,z)\bigotimes\Pi_w(dz)$
is measurable by Fubini, so $\int\Phi(Y,z)\bigotimes\Pi_w(dz)$ is $\cF_t$-measurable.
\end{proof}

\begin{lemma}[promise]\label{lem:promise}
For every $t\ge0$ and every $x$ pending after step $t$, $\Pp^*(H_x\mid\cF_t)>1-\delta$ almost surely.
\end{lemma}
\begin{proof}
Let $t_0\le t$ be the step at which $x$ was queued and $u_0,\dots,u_k$ its parent's chain. $H_x$ is a measurable
function of $(\eta_{u_0},\dots,\eta_{u_k})$, which are $\cF_{t_0}$-measurable, and of $\eta_x$, and
$x\notin\Rev_t$. By Lemma~\ref{lem:freshness} with $S=\{x\}$ and $Y=(\eta_{u_0},\dots,\eta_{u_k})$, applied on each of
the countably many $\cF_t$-measurable events fixing $t_0$ and the chain,
$\Pp^*(H_x\mid\cF_t)=\int\1\{o\lr B_x\text{ in }\cG(\eta_{u_0}\cup\dots\cup\eta_{u_k}\cup\eta')\}\,\Pi_x(d\eta')$, which
is the number $b_x$ computed at step $t_0$ ($b^0_x$ if $t_0=0$). It exceeds $1-\delta$ by the rule for declaring
the parent good, or by the definition of $I'$ if $t_0=0$.
\end{proof}

\begin{lemma}[a pending vertex is rarely bad]\label{lem:bad}
For $t\ge0$, on the event that the queue is nonempty after step $t$,
$\Pp^*(v_{t+1}\text{ is declared bad}\mid\cF_t)<f$ almost surely.
\end{lemma}
\begin{proof}
Work on an $\cF_t$-measurable event that fixes $v=v_{t+1}$, its chain $u_0,\dots,u_k=v$ and the set $N$ of its
unvisited neighbours ($|N|\le4$). Fix $x\in N$ and put $G'=G(v)\cup Q_x$, $D=Q_v\cup Q_x$ and
$C_x=\{o\lr B_x\text{ in }G'\}$. Neither $v$ nor $x$ lies in $\Rev_t$, since $v$ is pending and $x$ unvisited, and
both differ from $(0,0)$. Let $F=\eta_{u_0}\cup\dots\cup\eta_{u_{k-1}}$, an $\cF_t$-measurable finite set with
$F\cap D=\varnothing$ and $o\in F$. By Lemma~\ref{lem:freshness} with $S=\{v,x\}$ and $Y=F$, conditionally on $\cF_t$ the
configuration $\eta\cap D$ is a Poisson process of intensity $q$ on $D$ and $F$ is fixed. So the conditional law
of $\eta\cap G'$ is $\Pp^{F,D}_q$, and Lemma~\ref{lem:relay} gives
\[
\Pp^*\bigl(o\lr B_v\text{ in }G',\ C_x^c\mid\cF_t\bigr)<(d+10)\beta.
\]
Since $G(v)\subset G'$, $H_v\subset\{o\lr B_v\text{ in }G'\}$, so $\Pp^*(H_v\setminus C_x\mid\cF_t)<(d+10)\beta$. On our event
$\cF_{t+1}=\cF_t\vee\sigma(\eta_v)$, $H_v\in\cF_{t+1}$, and $\Pp^*(C_x\mid\cF_{t+1})=b_x$ by Lemma~\ref{lem:freshness}
(with $S=\{x\}$ and $Y=(\eta_{u_0},\dots,\eta_{u_k})$, at time $t+1$). The tower property gives
$\E^*[\1_{H_v}(1-b_x)\mid\cF_t]<(d+10)\beta$, hence $\Pp^*(H_v\cap\{b_x\le1-\delta\}\mid\cF_t)<(d+10)\beta/\delta$.
Finally $v$ is bad if and only if $H_v$ fails or $H_v\cap\{b_x\le1-\delta\}$ occurs for some $x\in N$; with
Lemma~\ref{lem:promise} and (H2),
$\Pp^*(v\text{ bad}\mid\cF_t)<\delta+4(d+10)\beta/\delta<f$.
\end{proof}

As in~\cite{OpenAIZ3}, the relay estimate is applied before $\eta_v$ is revealed, not after conditioning
on $H_v$.

\begin{lemma}[bad sets]\label{lem:badset}
For every deterministic set $S$ of $k$ distinct vertices of $\Z^2$, the probability under $\Pp^*$ that all
vertices of $S$ are processed and declared bad is at most $f^k$.
\end{lemma}
\begin{proof}
If $(0,0)\in S$ the probability is $0$. Otherwise let $T_j$ be the step at which the $j$-th member of $S$, in order
of processing, is processed ($T_j=\infty$ if fewer than $j$ are ever processed), let $E_j$ be the event that
$T_j<\infty$ and the first $j$ processed members of $S$ are all bad, and let $E_0$ be the whole space. For finite
$t$, $\{T_j=t\}\cap E_{j-1}\in\cF_{t-1}$: before step $t$ one knows the next vertex, how many members of $S$ have
been processed and their labels. Lemma~\ref{lem:bad} at time $t-1$ gives
$\Pp^*(E_j)\le\sum_tf\,\Pp^*(T_j=t,\,E_{j-1})\le f\,\Pp^*(E_{j-1})$. Iterate.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:core}}

Run the exploration under $\Pp^*=\Pp_q(\cdot\mid I')$, which is defined by Lemma~\ref{lem:root}. Let $X$ be the set of
good vertices; $(0,0)\in X$. If $X$ is finite, only finitely many vertices are ever queued, since each good vertex
queues at most four, so the exploration stops; and every vertex outside $X$ adjacent to $X$ has been processed
and declared bad. Indeed the neighbours of the root were queued at step $0$; when a good $v\ne(0,0)$ was
processed, each of its neighbours was already visited or was queued then; visited vertices are eventually
processed; and a processed vertex not in $X$ is bad.

Apply Lemma~\ref{lem:contours} to $X$: its dual edge boundary contains a cycle in some $\mathcal C_n$. For each
candidate cycle fix the $k\ge n/7$ crossed primal edges with disjoint endpoints. If the candidate is a boundary
cycle of $X$, each of these edges has an endpoint outside $X$ adjacent to $X$, which is processed and bad. There
are $2^k$ ways to choose one endpoint per edge, each giving a deterministic set of $k$ distinct vertices, so by
Lemma~\ref{lem:badset} the candidate has probability at most $(2f)^k\le(2f)^{n/7}$, as $2f<1$. The union bound over
candidates and (H1) give
\[
\Pp^*(|X|<\infty)\le\sum_{n\ge1}2n\,3^n(2f)^{n/7}<1.
\]
On $\{|X|=\infty\}$, every good $v\ne(0,0)$ satisfies $H_v$, so the component of $o$ in $\cG(\eta)$ contains a point
of $\eta\cap B_v$; the boxes $B_v$ are pairwise disjoint, so this component is infinite. Hence
$\Pp_q(\Perc)\ge\Pp_q(I')\,\Pp^*(|X|=\infty)>0$.\qed

\begin{remark}
The infinite cluster is built inside the slab $\R^2\times[-10r,10r]^{d-2}$. So, under the standing assumptions,
the proof also produces percolation in a slab at $q$, without a separate slab theorem. This is a by-product,
not an input.
\end{remark}

\section{Proof of Theorem~\ref{thm:fixed} and Corollary~\ref{cor:continuity}}\label{sec:proofA}

Here the critical hypothesis is turned into the standing assumptions at $\lambda_c$. The argument follows the
choice of scales in~\cite[Lemma~3.3]{OpenAIZ3}.

\begin{lemma}[slab estimates at criticality]\label{lem:slab-crit}
Assume $0<\lambda_c<\infty$ and $\Pp_{\lambda_c}(\Perc)>0$. For every $\gamma\in(0,1)$ there is a positive integer $m$
such that $\Pp_{\lambda_c}(E^{m,\ell}_\fo(u))>1-\gamma/2$ for all real $\ell\ge m$, all $u\in\R^d$ and all $\fo\in\cO$.
\end{lemma}
\begin{proof}
By (S4), $\Pp_{\lambda_c}(\Perc)=1$. The events $\{$some point of $\eta\cap\Lam_m$ lies in an infinite component$\}$
increase to $\Perc$ as $m\to\infty$, so there is $m$ for which the probability that no point of $\eta\cap\Lam_m$ lies
in an infinite component is less than $(\gamma/2)^{\kappa_d}$. For $\ell\ge m$, Lemma~\ref{lem:exit} shows that
$\bigcap_\fo E^{m,\ell}_\fo(0)^c$ is contained in that event, and Lemma~\ref{lem:sqrt} concludes.
\end{proof}

\begin{lemma}[choice of scales]\label{lem:scales-crit}
Assume $0<\lambda_c<\infty$ and $\Pp_{\lambda_c}(\Perc)>0$. Then there are constants that satisfy the standing
assumptions at $\lambda=\lambda_c$.
\end{lemma}
\begin{proof}
The series in (H1) tends to $0$ as $f\downarrow0$; choose $f$. Choose $\delta<f$, then $\beta$, then $\tau$, then $\gamma$
so that (H2) holds. Lemma~\ref{lem:slab-crit} gives $m$ for this $\gamma$. Now $c_0(\lambda_c)>0$ and $V$ are fixed;
choose $\cL$, then $R$, then $r$ so that (H3) holds. None of these choices involves $q$. Since $2r>m$,
Lemma~\ref{lem:slab-crit} at $\ell\in\{2r,10r-1\}$ and Lemma~\ref{lem:lower} give $q\in(\lambda_c/2,\lambda_c)$
satisfying (H4).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
If $\lambda_c=0$ there is nothing to prove. Assume $0<\lambda_c<\infty$ and, for a contradiction,
$\Pp_{\lambda_c}(\Perc)>0$. Lemma~\ref{lem:scales-crit} and Proposition~\ref{prop:core} give $\Pp_q(\Perc)>0$ for some
$q<\lambda_c$, which contradicts the definition of $\lambda_c$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:continuity}]
By Lemma~\ref{lem:lambda-bounds}, $\lambda_c<\infty$. By the Mecke formula,
$\E_\lambda[\#\{x\in\eta\cap[0,1]^d:x\text{ lies in an infinite component of }\cG(\eta)\}]=\lambda\theta(\lambda)$, so by
translation invariance and a countable union of unit cubes, $\theta(\lambda)=0$ if and only if
$\Pp_\lambda(\Perc)=0$. Theorem~\ref{thm:fixed} therefore gives $\theta(\lambda_c)=0$. Let
$\theta_n(\lambda)$ be as in Section~\ref{sec:main}. Its event is determined by $\eta\cap\Lam_{n+1}$: along a path from
$0$ that leaves $\Lam_n$, the first point outside $\Lam_n$ lies in $\Lam_{n+1}$, since each step has length at most
$1$, and the earlier points lie in $\Lam_n$. So $\theta_n$ is continuous in $\lambda$ by (S3), and it decreases to
$\theta(\lambda)$ as $n\to\infty$, since $\eta$ is locally finite. Given $\varepsilon>0$, pick $n$ with
$\theta_n(\lambda_c)<\varepsilon$; then $\theta(\lambda)\le\theta_n(\lambda)<\varepsilon$ for $\lambda$ close to $\lambda_c$.
\end{proof}

\section{Bounded random radii}\label{sec:radii}

\subsection{Proof of Theorem~\ref{thm:radii}}

Let $\nu$ and $\rho_{\max}$ be as in Theorem~\ref{thm:radii}; we may take $\rho_{\max}>0$. A configuration is now a
locally finite subset of $\R^d\times[0,\rho_{\max}]$; we write $(x,\rho_x)$ for its elements and call them
\emph{marked points}. Since the configuration is locally finite and the radii are bounded, the occupied set
$\bigcup B(x,\rho_x)$ has an unbounded component if and only if $\cG(\omega)$ has an infinite component. Rescaling
space, we assume $2\rho_{\max}=1$; then adjacent marked points have positions at distance at most $1$. Fix
$\rho_0\in(0,\rho_{\max}]$ with $\nu_0=\nu([\rho_0,\rho_{\max}])>0$, which exists because $\nu\ne\delta_0$.
``Increasing'' means increasing under the addition of marked points; no monotonicity in the radii is used. A
marked point \emph{lies in} a Borel set $G\subset\R^d$ if its position does, $\omega_G$ is the set of marked
points with positions in $G$, and $|\cdot|$ on subsets of $\R^d\times[0,\rho_{\max}]$ denotes Lebesgue measure
$\otimes\,\nu$.

Read Sections~\ref{sec:prelim}--\ref{sec:proofA} with ``point'' replaced by ``marked point'' and the adjacency
$|x-y|\le1$ replaced by $\sim$. The steps that change are the following.

\paragraph{(B1) Standard facts.} (S1) holds for restrictions of the marked process to disjoint Borel subsets of
$\R^d\times[0,\rho_{\max}]$. (S2) holds for Poisson processes on any measurable space with $\sigma$-finite
intensity~\cite[Theorem~20.4]{LastPenrose2017}; see~\cite[\S2]{DuminilCopinRaoufiTassion2020} for this marked
process. In (S3), for bounded $G\subset\R^d$ and $A\in\sigma(\eta_{G\times[0,\rho_{\max}]})$,
$\Pp_\lambda(A)=\sum_ne^{-\lambda|G|}(\lambda|G|)^n/n!\cdot\pi_n(A)$, where $\pi_n$ refers to $n$ independent points of law
$(\1_G\,dx/|G|)\otimes\nu$. In (S4), degrees in $\cG(\eta)$ are finite because the range is at most $1$ and $\eta$ is
locally finite. (S5) holds for translations and signed coordinate permutations acting on positions, with radii
unchanged.

\paragraph{(B2) Dense boxes.} Let $n$ be an integer with $n\ge\sqrt{d+3}/\rho_0$ and $s=1/n$, so that
$s\sqrt{d+3}\le\rho_0$. Divide $\Lam_b(u)$ into the $(2bn)^d$ closed subcubes of the grid $u+s\Z^d$, and let
$\Dense_b(u)$ be the event that every subcube contains the position of a marked point of radius at least
$\rho_0$ (a \emph{big} point). It is increasing, determined by $\omega_{\Lam_b(u)}$, and, by null boundaries and (S1)
as in Section~\ref{sec:prelim}, $\Pp_\lambda(\Dense_b(u))=(1-e^{-\lambda\nu_0s^d})^{(2bn)^d}$, nondecreasing in $\lambda$.
Lemma~\ref{lem:dense} holds: pick one big point $y_Q$ in each subcube $Q$; a marked point $x$ in $Q$ with $x\ne y_Q$
satisfies $|x-y_Q|\le s\sqrt d\le\rho_0\le\rho_{y_Q}\le\rho_x+\rho_{y_Q}$, so $x\sim y_Q$; for face-adjacent $Q,Q'$,
$|y_Q-y_{Q'}|\le s\sqrt{d+3}\le\rho_0\le\rho_{y_Q}+\rho_{y_{Q'}}$; and the face-adjacency graph of the subcubes is
connected. A point of radius $0$ is allowed; it is adjacent to $y_Q$.

\paragraph{(B3) The failure comparison.} Lemma~\ref{lem:gluing} holds in the following form. Let $F$ be a finite
set of marked points, $\mu$ a finite absolutely continuous measure on $\R^d$ with bounded support $S$, and
$\omega=F\cup\eta$ with $\eta$ a Poisson process of intensity $\mu\otimes\nu$ on $\R^d\times[0,\rho_{\max}]$; let $o\in F$,
$A\subset F$ and $T\subset\R^d$ Borel, where $x\lr T$ means that $x$ is connected to a marked point with position in
$T$. If $\Pp(a\lr T)\ge1-b$ for all $a\in A$, then $\Pp(o\lr A,\ o\nlr T)\le b$.

For the proof, partition $S$ into Borel cells of diameter at most $\varepsilon/2$, each inside $T$ or disjoint from
$T$, and $[0,\rho_{\max}]$ into intervals of length at most $\varepsilon/2$; the products $Q_1,\dots,Q_N$ partition
$S\times[0,\rho_{\max}]$. Pick $(c_i,\rho_i)\in Q_i$. The finite graph $G_\varepsilon$ on $F\sqcup\{1,\dots,N\}$ has
$f\sim f'$ if the marked points are adjacent, $f\sim i$ if $|f-c_i|\le\rho_f+\rho_i$, and $i\sim i'$ if
$|c_i-c_{i'}|\le\rho_i+\rho_{i'}$. Each $f$ is open with probability $1$, and cell $i$ is open if $\eta(Q_i)\ge1$, with
probability $1-e^{-(\mu\otimes\nu)(Q_i)}$, independently by (S1). Put $T_\varepsilon=(F\cap T)\cup\{i:\text{the position
projection of }Q_i\text{ lies in }T\}$. The good event $\Omega_\varepsilon$ requires (i) at most one point per cell,
(ii) no pair $x\ne y$ of $\eta$ with $\bigl||x-y|-\rho_x-\rho_y\bigr|\le2\varepsilon$, and (iii) no $x\in\eta$, $f\in F$ with
$\bigl||x-f|-\rho_x-\rho_f\bigr|\le\varepsilon$. For $x\in\eta$ in cell $i$, $|x-c_i|\le\varepsilon/2$ and
$|\rho_x-\rho_i|\le\varepsilon/2$, so $|c_i-c_{i'}|-\rho_i-\rho_{i'}$ differs from $|x-y|-\rho_x-\rho_y$ by at most
$2\varepsilon$, and by at most $\varepsilon$ for a pair with one fixed point. On $\Omega_\varepsilon$, adjacency and
membership in $T$ are therefore preserved by $x\mapsto i(x)$, exactly as in Section~\ref{sec:gluing}. By the Mecke
formula,
\begin{align*}
\Pp(\Omega_\varepsilon^c)\le\sum_i\frac{(\mu\otimes\nu)(Q_i)^2}2
&+\iint\nu(d\rho)\nu(d\rho')(\mu\otimes\mu)\bigl\{\bigl||x-y|-\rho-\rho'\bigr|\le2\varepsilon\bigr\}\\
&+\sum_{f\in F}\int\nu(d\rho)\,\mu\bigl\{\bigl||x-f|-\rho-\rho_f\bigr|\le\varepsilon\bigr\}.
\end{align*}
The first term tends to $0$ because $(\mu\otimes\nu)(Q_i)$ is at most the $\mu$-mass of the position projection of
$Q_i$. For fixed $(\rho,\rho')$ the sets in the other terms decrease to spheres, or to the diagonal or a point if the
radius vanishes, which are null for $\mu\otimes\mu$ or $\mu$ because $\mu$ is absolutely continuous; dominated
convergence in $(\rho,\rho')$ finishes, and the conclusion follows from Theorem~\ref{thm:failure-graph} as in
Section~\ref{sec:gluing}.

\paragraph{(B4) Slabs and constants.} In the definition of $E^{m,\ell}_\fo(u)$ replace $|x_t-x_{t-1}|\le1$ by
$x_{t-1}\sim x_t$. The event is increasing and determined by $\omega_{\Lam_{\ell+1}(u)}$, because the path in its
definition has all positions in $\Lam_{\ell+1}(u)$. Lemma~\ref{lem:exit} holds because adjacent positions are at
distance at most $1$, and Lemmas~\ref{lem:sqrt} and~\ref{lem:lower} use only (S2), (S3) and (S5). In (H3),
$c_0(\lambda)=(1-e^{-(\lambda/2)\nu_0s^d})^{(2mn)^d}$ and $V=(2m)^d$, and~\eqref{eq:monotone} is unchanged.

\paragraph{(B5) The extension estimate.} In Lemma~\ref{lem:extension} replace $W_j$ by the entrance set in marked
space,
\[
W_j=\bigl\{(y,\rho)\in C_j\times[0,\rho_{\max}]:(y,\rho)\sim x\text{ for some }x\in\cK_j\bigr\},
\]
with $|W_j|=(\mathrm{Leb}\otimes\nu)(W_j)$, a $\zeta_j$-measurable quantity. In (a), the first point $x_t$ of a path from
$o$ to $B$ that lies in $C_j$ is adjacent to $x_{t-1}\in\cK_j$, so it lies in $W_j$. In (b),
$\Pp(\xi_j(W_j)=0\mid\zeta_j)=e^{-q|W_j|}$, because $\xi_j$ is a Poisson process of intensity $q\,dx\otimes\nu$ on
$C_j\times[0,\rho_{\max}]$, independent of $\zeta_j$. In (c), on $\Bl_j$ the component of $o$ is $\cK_j$, which lies
outside $B^{(j)}$; its positions are at Euclidean distance greater than $1$ from $C_i$ for $i<j$, and adjacency needs
distance at most $1$, so $W_i=\varnothing$. Steps~2 and~3 are unchanged, with $O_a=\Dense_m(v(a))$ in the sense of
(B2) and $x_a$ the marked point of $\xi$ with position in $U_a$ closest to $v(a)$ (ties broken lexicographically in
position and radius); in Claim~\ref{cl:quality}, the path of $E_a$ starts at a marked point with position in $U_a$,
so $x_a\lr x_0$ by (B2). In Step~4, $w_a=(\mathrm{Leb}\otimes\nu)(W\cap(U_a\times[0,\rho_{\max}]))\le V$ and
$\Succ_a=O_a\cap\{\xi(W\cap(U_a\times[0,\rho_{\max}]))\ge1\}$; in (f), a marked point $z$ in
$W\cap(U_a\times[0,\rho_{\max}])$ is adjacent to a point of $\cK$, so $o\lr z$, and $z\lr x_a$ by (B2); (g) holds by
(S2), and $\sum_\kappa\sum_{a\in\cA_\kappa}w_a\ge|W|$ because $\bigcup_aU_a=C$. Step~5 uses (B3) with fixed set
$F\cup\xi$ and $\mu=q\1_{H\setminus C}\,dx$.

\paragraph{(B6) Relay, exploration and conclusion.} Lemma~\ref{lem:relay} uses only Lemma~\ref{lem:extension} and the
geometry of boxes, and is unchanged. In Section~\ref{sec:exploration}, $I=\Dense_{10r}(0)$ in the sense of (B2), and $o$
is the marked point of $\eta_{(0,0)}$ with position closest to $0$; the path in the proof of Lemma~\ref{lem:root} ends
at a marked point with position in $F^+_\fo(c',\ell')\subset Q_{(0,0)}$, which is joined to $o$ by (B2).
Lemma~\ref{lem:freshness} uses (S1) for the restrictions to $Q_v\times[0,\rho_{\max}]$ (after discarding the null event
that some position lies on the boundary of some $Q_v$), and the fact that connections inside a union of cubes
depend only on the marked points with positions there. With these changes, Proposition~\ref{prop:core} at
$\lambda=\lambda_c$ and Section~\ref{sec:proofA} give Theorem~\ref{thm:radii}.\qed

\medskip
Bounded radii are used in four places: (i) a path cannot jump over a layer of thickness $1$
(Lemma~\ref{lem:exit} and (a), (c) of Lemma~\ref{lem:extension}); (ii) degrees are finite in (S4); (iii) the rescaling
$2\rho_{\max}=1$; and (iv) (B3) splits $[0,\rho_{\max}]$ into finitely many intervals, so that $G_\varepsilon$ is a
finite graph. Locality is not among these uses: for any radius law, $E^{m,\ell}_\fo(u)$ is determined by the marked
points with positions in $\Lam_{\ell+1}(u)$, and connections ``in $G$'' use only marked points with positions in
$G$.

\subsection{The capacity functional}\label{sec:capacity}

In this subsection $F$ denotes a measure, as in~\cite{LastPenroseZuyev2017} and Corollary~\ref{cor:capacity}: a finite
nonzero Borel measure on $[0,\infty)$ with $F(\{0\})=0$ and $F((b,\infty))=0$ for some $b<\infty$. For $t\ge0$ the
process $\Phi$ has law $\Pp_{tF}$, Poisson on $\R^d\times[0,\infty)$ with intensity $t\,dx\,F(dr)$, and $\Phi=0$ when
$t=0$. We write $Z=Z(\Phi)$ for the union of the balls and $Z_\infty$ for the union of its unbounded components. We
prove the following more detailed form of Corollary~\ref{cor:capacity}.

\begin{proposition}\label{prop:capacity}
Let $d\ge2$, let $F$ be as above and let $L\subset\R^d$ be compact. Then:
\begin{itemize}
\item[(i)] $\theta_L(tF)=0$ for all $t\in[0,t_c(F)]$;
\item[(ii)] $t\mapsto\theta_L(tF)$ is nondecreasing and right-continuous on $[0,\infty)$;
\item[(iii)] $t\mapsto\theta_L(tF)$ is continuous on $[0,t_c(F)]$, and at $t_c(F)$ from both sides;
\item[(iv)] $t\mapsto\theta_L(tF)$ is continuous on $[0,\infty)$; in particular so is $t\mapsto\theta(tF)$.
\end{itemize}
Parts (i)--(iii) use Theorem~\ref{thm:radii}; part (iv) uses in addition~\cite[Theorem~3.2]{LastPenroseZuyev2017}.
\end{proposition}

\begin{proof}
\emph{Step 0: almost sure properties.} $\Pp_{tF}$-almost surely, $\Phi$ is locally finite and all radii lie in $(0,b]$;
fix such a configuration $\varphi$. Then only finitely many balls meet any bounded set (P1). Every component $C$ of
$Z(\varphi)$ is the union of the balls it contains, and the intersection graph of those balls is connected (P2):
otherwise the balls split into two classes with no intersecting pair, whose unions are closed by local
finiteness, disjoint and nonempty, contradicting the connectedness of $C$. Consequently $Z_\infty(\varphi)\ne\varnothing$
if and only if the intersection graph has an infinite component, by bounded radii and local finiteness. If
$\varphi\le\varphi'$ then $Z_\infty(\varphi)\subset Z_\infty(\varphi')$, so $\{L\cap Z_\infty\ne\varnothing\}$ is increasing;
superposition ($\Phi_{tF}$ has the law of $\Phi_{sF}+\Phi'_{(t-s)F}$) then makes $t\mapsto\theta_L(tF)$ nondecreasing.

\emph{Step 1: local approximation.} Fix $n_0$ with $L\subset\Lam_{n_0}$, and for $n\ge n_0$ let $A_n$ be the event that
some component of $Z(\Phi)$ meets both $L$ and $\R^d\setminus\Lam_n$.
\begin{itemize}
\item[(a)] By (P2), $A_n$ holds if and only if there are balls $B_1,\dots,B_k$ of $\Phi$ with $B_1\cap L\ne\varnothing$,
$B_i\cap B_{i+1}\ne\varnothing$, $B_1,\dots,B_{k-1}\subset\Lam_n$ and $B_k\not\subset\Lam_n$: take the first ball along a path in
the intersection graph that leaves $\Lam_n$. The ball $B_k$ meets $\Lam_n$, so all centres lie in $\Lam_{n+b}$. Hence
$A_n$ is determined by the restriction of $\Phi$ to $\Lam_{n+b}\times[0,b]$.
\item[(b)] The events $A_n$ decrease in $n$, and $\bigcap_nA_n=\{L\cap Z_\infty\ne\varnothing\}$. The inclusion $\supseteq$ is
clear. For $\subseteq$: by (P1) and (P2) only finitely many components meet $L$, so one of them leaves every
$\Lam_n$ and is therefore unbounded.
\item[(c)] That restriction is a Poisson process with total mass $tm_n$, where $m_n=(2n+2b)^d|F|$, and given $k$
points they are independent with a law that does not depend on $t$. So
$\Pp_{tF}(A_n)=\sum_ke^{-tm_n}(tm_n)^k/k!\cdot\pi_{n,k}$ with $\pi_{n,k}\in[0,1]$, which is continuous in $t$.
\end{itemize}

\emph{Step 2: vanishing on $[0,t_c]$.} First, $\theta(tF)=0$ implies $\Pp_{tF}(Z_\infty\ne\varnothing)=0$. Indeed, on
$\{Z_\infty\ne\varnothing\}$, $Z_\infty$ contains a ball of positive radius, hence some point of $\mathbb Q^d$; by
stationarity $\Pp(q\in Z_\infty)=\theta(tF)$ for each $q\in\mathbb Q^d$, and this event is measurable by Step~1(b); so
$\Pp(Z_\infty\ne\varnothing)\le\sum_q\theta(tF)=0$. Next, under $\Pp_{tF}$, $\Phi$ is the model of Theorem~\ref{thm:radii}
with $\lambda=t|F|$ and $\nu=F/|F|$, which has bounded support and $\nu\ne\delta_0$, and $\{Z_\infty\ne\varnothing\}=\Perc$.
Hence $\theta(tF)=0$ if and only if $\Pp_{t|F|}(\Perc)=0$. Both conditions define initial segments in $t$, so
$t_c(F)=\lambda_c/|F|$. For $t<t_c(F)$, $\theta(tF)=0$ by monotonicity, so $\theta_L(tF)=0$. If $\lambda_c<\infty$,
Theorem~\ref{thm:radii} gives $\Pp_{t_c(F)F}(Z_\infty\ne\varnothing)=0$, so $\theta_L(t_c(F)F)=0$. This proves (i).

\emph{Step 3: right-continuity.} By Step~1(b), $\theta_L(tF)=\inf_n\Pp_{tF}(A_n)$, an infimum of continuous functions,
hence upper semicontinuous. A nondecreasing upper semicontinuous function is right-continuous: the limit from the
right exists and is at least the value at $t$, and the upper limit is at most that value. This proves (ii), and (iii)
follows from (i) and (ii).

\emph{Step 4: above $t_c$.} Apply~\cite[Theorem~3.2]{LastPenroseZuyev2017} to the probability measure $F'=F/|F|$, which
has bounded support and no atom at $0$. Since $\theta_L(tF)=\theta_L((t|F|)F')$ and $t_c(F')=|F|\,t_c(F)$, the function
$t\mapsto\theta_L(tF)$ is infinitely differentiable on $(t_c(F),\infty)$. This proves (iv).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:capacity}]
Vanishing and continuity are parts (i) and (iv) of Proposition~\ref{prop:capacity}. Let $L\ne\varnothing$, and let
$F'=F/|F|$ and $b$ be as above. By~\cite[p.~5]{LastPenroseZuyev2017}, $0<t_c(F')<\infty$. With $\theta_L(t_c(F')F')=0$
from part (i), the bound~\cite[(3.7)]{LastPenroseZuyev2017} gives
\[
\frac{\theta_L(sF')}{s-t_c(F')}\ge\frac{\alpha}{t_c(F')}+o(1)\qquad\text{as }s\downarrow t_c(F'),
\qquad\alpha=\Pp_{t_c(F')F'}\{B(0,b)\subset Z\}>0,
\]
where $\alpha>0$ because with positive probability finitely many balls of radius bounded below cover $B(0,b)$. The
left derivative of $t\mapsto\theta_L(tF)$ at $t_c(F)$ is $0$ by part (i), and the right lower derivative is at least
$|F|\alpha/t_c(F')>0$. So $t\mapsto\theta_L(tF)$ is not differentiable at $t_c(F)$.
\end{proof}

\section{An explicit rate at the critical intensity}\label{sec:rate}

In this section the radius is fixed. For integers $1\le m\le L$ let
\[
A(m,L)=\bigl\{\exists\,k\ge1,\ x_0,\dots,x_k\in\eta:\ x_0\in\Lam_m,\ x_1,\dots,x_{k-1}\in\Lam_L,\ x_k\notin\Lam_L,\
|x_t-x_{t-1}|\le1\ \forall t\bigr\},
\]
the event that $\Lam_m$ is joined to the complement of $\Lam_L$. It is increasing and measurable.

\subsection{A finite-size criterion}

The proof of Theorem~\ref{thm:fixed} uses the hypothesis $\Pp_{\lambda_c}(\Perc)>0$ only to produce the slab
estimates of Lemma~\ref{lem:slab-crit} at two radii. A single crossing probability close to $1$ produces them as
well. This is the continuum analogue of the finite-size criterion that~\cite{PeiRate} extracts from the lattice
proof of~\cite{OpenAIZ3}.

\begin{proposition}[finite-size criterion]\label{prop:fsc}
Let $d\ge2$, let $f,\delta,\beta,\tau,\gamma\in(0,1)$ satisfy \textup{(H1)} and \textup{(H2)}, and let $\lambda>0$, positive
integers $m,R,r$ and a real $\cL>0$ satisfy \textup{(H3)}. If
\[
\Pp_\lambda\bigl(A(m,10r-1)\bigr)>1-(\gamma/2)^{\kappa_d},
\]
then $\Pp_q(\Perc)>0$ for some $q\in(\lambda/2,\lambda)$; in particular $\lambda>\lambda_c$.
\end{proposition}
\begin{proof}
Put $L=10r-1$ and let $\ell\in\{2r,10r-1\}$; then $m\le\ell\le L$, since $2r>m$ by (H3). A path witnessing $A(m,L)$
starts in $\Lam_m$ and ends outside $\Lam_L\supseteq\Lam_\ell$, so by Lemma~\ref{lem:exit},
$A(m,L)\subset\bigcup_\fo E^{m,\ell}_\fo(0)$. Hence
$\Pp_\lambda(\bigcap_\fo E^{m,\ell}_\fo(0)^c)\le1-\Pp_\lambda(A(m,L))<(\gamma/2)^{\kappa_d}$, and Lemma~\ref{lem:sqrt} gives
$\Pp_\lambda(E^{m,\ell}_\fo(u))>1-\gamma/2$ for $\ell\in\{2r,10r-1\}$, all $u$ and all $\fo$. Lemma~\ref{lem:lower} gives
$q\in(\lambda/2,\lambda)$ satisfying (H4), and Proposition~\ref{prop:core} gives $\Pp_q(\Perc)>0$. Then $q\ge\lambda_c$, so
$\lambda>\lambda_c$.
\end{proof}

No $0$--$1$ law and no infinite cluster at $\lambda$ is used.

\subsection{The annulus converter}

The following lemma turns the failure of the criterion at every scale into a rate. It is the continuum form of the
converter of~\cite{PeiRate}. The only difference from the lattice is a buffer of width $1$ between consecutive
annuli: a Poisson point near the boundary of an annulus belongs to exactly one annulus, and a path cannot jump over
the buffer.

\begin{lemma}[annulus converter]\label{lem:converter}
Let $\lambda\ge0$ and $c\in(0,1)$. Suppose that for every integer $m\ge1$ an integer $r(m)\ge1$ with $10r(m)-1\ge m$ is
given such that $\Pp_\lambda(A(m,10r(m)-1))\le1-c$. Let $m_0=1$, $m_{i+1}=10r(m_i)+1$ and $k(N)=\max\{k:m_k\le N\}$.
Then $\theta_N(\lambda)\le(1-c)^{k(N)}$ for every $N\ge1$.
\end{lemma}
\begin{proof}
Write $L_i=10r(m_i)-1$, $A_i=A(m_i,L_i)$ and $\mathrm{Ann}_i=\{x:m_i-1<|x|_\infty\le L_i+1\}$.

\emph{(a) $A_i\in\sigma(\eta\cap\mathrm{Ann}_i)$.} Let $A_i'$ be $A_i$ with the extra requirement
$x_0,\dots,x_k\in\mathrm{Ann}_i$; then $A_i'\in\sigma(\eta\cap\mathrm{Ann}_i)$ and $A_i'\subset A_i$. Conversely, let
$x_0,\dots,x_k$ witness $A_i$ and let $t=\max\{s:x_s\in\Lam_{m_i}\}$; $t<k$ because $x_k\notin\Lam_{L_i}\supseteq\Lam_{m_i}$.
Then $x_{t+1},\dots,x_k\notin\Lam_{m_i}$, and $|x_{t+1}|_\infty>m_i$ with $|x_t-x_{t+1}|_\infty\le1$ gives
$|x_t|_\infty>m_i-1$. Also $x_{t+1},\dots,x_{k-1}\in\Lam_{L_i}$, and $x_k\in\Lam_{L_i+1}$ because
$|x_k-x_{k-1}|_\infty\le1$ and $x_{k-1}\in\Lam_{L_i}$ (if $k-1=t$, then $x_{k-1}=x_t\in\Lam_{m_i}\subset\Lam_{L_i}$). So
$x_t,\dots,x_k$ witnesses $A_i'$, with $k-t\ge1$ steps and start $x_t\in\Lam_{m_i}$. Hence $A_i=A_i'$.

\emph{(b) The annuli are pairwise disjoint.} $\mathrm{Ann}_{i+1}$ starts at sup-norm greater than
$m_{i+1}-1=10r(m_i)=L_i+1$, where $\mathrm{Ann}_i$ ends, and $m_i$ increases in $i$. By (S1), the events
$A_0,A_1,\dots$ are independent.

\emph{(c) Inclusion.} Let $i<k(N)$, so that $m_{i+1}\le N$ and $L_i<m_{i+1}\le N$. On the event that $0$ is joined in
$\cG(\eta\cup\{0\})$ to a point outside $\Lam_N$, take a self-avoiding path $0=y_0,y_1,\dots,y_K$ with $y_K\notin\Lam_N$;
then $K\ge1$ and $y_1,\dots,y_K\in\eta$. Since $|y_1|\le1$, $y_1\in\Lam_1\subset\Lam_{m_i}$. Also
$y_K\notin\Lam_N\supseteq\Lam_{L_i}$; let $K'=\min\{s\ge1:y_s\notin\Lam_{L_i}\}$. As $y_1\in\Lam_1\subset\Lam_{L_i}$, $K'\ge2$,
and $y_1,\dots,y_{K'}$ witnesses $A_i$ with $K'-1\ge1$ steps. So
\[
\theta_N(\lambda)\le\Pp_\lambda\Bigl(\bigcap_{i<k(N)}A_i\Bigr)=\prod_{i<k(N)}\Pp_\lambda(A_i)\le(1-c)^{k(N)}.\qedhere
\]
\end{proof}

\subsection{Explicit bounds on the critical intensity}

To make the scales explicit we need explicit bounds on $\lambda_c$. Any bounds would do.

\begin{lemma}\label{lem:lambda-bounds}
For $d\ge2$, $\lambda_-=1/\omega_d\le\lambda_c\le\lambda_+=8\ln(10)\,n_d^d$, where $\omega_d$ is the volume of the
Euclidean unit ball.
\end{lemma}
\begin{proof}
\emph{Lower bound.} For $n\ge1$, by the multivariate Mecke formula,
\[
\E_\lambda\#\bigl\{(x_1,\dots,x_n)\in\eta^n\text{ pairwise distinct}:|x_1|\le1,\ |x_t-x_{t-1}|\le1\ (2\le t\le n)\bigr\}=(\lambda\omega_d)^n.
\]
If the component of $0$ in $\cG(\eta\cup\{0\})$ is infinite, it is locally finite, so it has a vertex at graph distance
at least $n$ from $0$, and a geodesic gives a path $0,x_1,\dots,x_n$ with distinct $x_t\in\eta$. So
$\theta(\lambda)\le(\lambda\omega_d)^n\to0$ for $\lambda<1/\omega_d$. By the Mecke identity of
Corollary~\ref{cor:continuity}'s proof and translation invariance, $\Pp_\lambda(\Perc)=0$ for $\lambda<\lambda_-$.

\emph{Upper bound.} For $z\in\Z^2$ put $K_z=s(z_1,z_2,0,\dots,0)+[0,s)^d$. The cells $K_z$ are disjoint; call $z$ open if
$\eta(K_z)\ge1$. By (S1) these are independent with probability $p=1-e^{-\lambda s^d}$. If $z,z'$ are nearest neighbours
in $\Z^2$ and $x\in K_z$, $y\in K_{z'}$, then $|x-y|^2<(2s)^2+(d-1)s^2=(d+3)s^2\le1$. Choosing one point of $\eta$ in each
open $K_z$, an infinite open cluster of site percolation on $\Z^2$ yields an infinite component of $\cG(\eta)$. At
$\lambda=\lambda_+$, $1-p=e^{-\lambda_+s^d}=10^{-8}$. If $0$ is open and its open cluster $X$ in $\Z^2$ is finite, then by
Lemma~\ref{lem:contours} the dual boundary of $X$ contains a cycle in some $\mathcal C_n$, and each of the $k\ge n/7$
selected crossed edges of that cycle has an endpoint outside $X$ adjacent to $X$, which is closed; a union over the
$2^k$ choices of one endpoint per edge bounds the probability of each candidate cycle by $[2(1-p)]^{n/7}$. Hence
\[
\Pp_p(0\text{ is not in an infinite open cluster})\le(1-p)+\sum_{n\ge1}2n\,3^n[2(1-p)]^{n/7}\le10^{-8}+0.8226<1,
\]
using $(2\cdot10^{-8})^{1/7}\le0.0795$ (as $0.0795^7\ge2\cdot10^{-8}$), $y=3\cdot0.0795=0.2385$ and
$\sum_n2ny^n=2y/(1-y)^2\le0.82259$. So $\Pp_{\lambda_+}(\Perc)>0$ and $\lambda_c\le\lambda_+$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rate} and its corollaries}\label{sec:proof-rate}

\paragraph{The constants.} Let $\delta$, $\beta_d$, $\gamma_d$, $\kappa_d$ and $c_*=c_*(d)$ be as in
Theorem~\ref{thm:rate}, let $\lambda_-$ and $\lambda_+$ be as in Lemma~\ref{lem:lambda-bounds}, and put
$f=10^{-8}$ and $\tau_d=\beta_d/5$. For each integer $m\ge1$ let
\[
c_-(m)=\bigl(1-e^{-\lambda_-s^d/2}\bigr)^{(2mn_d)^d},\qquad V(m)=(2m)^d,\qquad
\cL(m)=\Bigl\lfloor\frac{16\cdot4^dV(m)}{\beta_d\,c_-(m)\,(1-e^{-\lambda_-/2})}\Bigr\rfloor+1,
\]
\[
R(m)=m+\Bigl\lfloor\frac{4e^{\lambda_+\cL(m)}}{\beta_d}\Bigr\rfloor+1,\qquad r(m)=100(d+10)(R(m)+1)+1.
\]
Let $m_0=1$, $m_{i+1}=10r(m_i)+1$, and $k(N)=\max\{k\ge0:m_k\le N\}$, the number of these scales in
$(1,N]$. We prove the sharper bound
\begin{equation}\label{eq:rate-sharp}
\theta_N(\lambda_c)\le\bigl(1-c_*\bigr)^{k(N)}\qquad\text{for every }N\ge1.
\end{equation}
It implies Theorem~\ref{thm:rate}: by Lemma~\ref{lem:count}, $k(N)\ge\lfloor(\logs N+2-j_1(d))/3\rfloor$, and
$t\mapsto(1-c_*)^t$ is decreasing.

\begin{proof}[Proof of~\eqref{eq:rate-sharp} and Theorem~\ref{thm:rate}]
\emph{The budgets.} The constants $f,\delta,\beta_d,\tau_d,\gamma_d$ satisfy (H1) and (H2). For
(H1), $(2f)^{1/7}\le0.0795$, so with $y=0.2385$, $\sum_n2n\,3^n(2f)^{n/7}\le2y/(1-y)^2\le0.82259<1$. For (H2),
$\delta+4(d+10)\beta_d/\delta=\delta+4\delta/5<2\delta=f$; $\tau_d=\beta_d/5<\beta_d/4$; $2\gamma_d/\tau_d=\beta_d/5<\beta_d/4$;
and $4\gamma_d=4\beta_d^2/50<\delta$.

\emph{The scales satisfy (H3) at $\lambda=\lambda_c$.} By Lemma~\ref{lem:lambda-bounds}, $\lambda_c\in[\lambda_-,\lambda_+]$, so
$\lambda_c>0$. Fix $m\ge1$ and put $\cL=\cL(m)$, $R=R(m)$, $r=r(m)$. Then $c_0(\lambda_c)\ge c_-(m)$ and
$1-e^{-(\lambda_c/2)V}\ge1-e^{-\lambda_-/2}$ (as $V\ge1$), so
$\mu_0(\lambda_c)\ge c_-(m)(1-e^{-\lambda_-/2})\cL/(4^dV)>16/\beta_d$, that is, $4/\mu_0(\lambda_c)<\beta_d/4$. Next
$R-m>4e^{\lambda_+\cL}/\beta_d\ge4e^{\lambda_c\cL}/\beta_d$, so $e^{\lambda_c\cL}/(R-m)<\beta_d/4$, and $R>m$. Finally
$r>100(d+10)(R+1)$, and $10r-1\ge m$.

\emph{Conclusion.} If $\Pp_{\lambda_c}(A(m,10r(m)-1))>1-c_*$ for some $m$, Proposition~\ref{prop:fsc} at $\lambda=\lambda_c$
(note $c_*=(\gamma_d/2)^{\kappa_d}$) gives $\Pp_q(\Perc)>0$ for some $q<\lambda_c$, contradicting the definition of $\lambda_c$.
So $\Pp_{\lambda_c}(A(m,10r(m)-1))\le1-c_*$ for every $m\ge1$, and Lemma~\ref{lem:converter} gives~\eqref{eq:rate-sharp}.
Theorem~\ref{thm:rate} follows as explained above, and its final display follows from $j_1=5$ and $1-c_*\le e^{-c_*}$.
\end{proof}

The proof uses neither Theorem~\ref{thm:fixed} nor a $0$--$1$ law; it uses the gluing input through
Lemma~\ref{lem:gluing}, and only the definition of $\lambda_c$ at the critical intensity.

\begin{proof}[Proof of Corollary~\ref{cor:modulus}]
Couple $\eta_\lambda=\eta_{\lambda_c}\cup\eta'$ with $\eta'$ an independent Poisson process of intensity $\lambda-\lambda_c$. The
event defining $\theta_n$ is increasing and determined by $\eta\cap\Lam_{n+1}$ (proof of Corollary~\ref{cor:continuity}),
so it can hold for $\eta_\lambda$ and fail for $\eta_{\lambda_c}$ only if $\eta'(\Lam_{n+1})\ge1$, which has probability at most
$(\lambda-\lambda_c)(2n+2)^d$. Hence $\theta(\lambda)\le\theta_n(\lambda)\le\theta_n(\lambda_c)+(\lambda-\lambda_c)(2n+2)^d$. With
$n=n_\varepsilon=\lfloor\varepsilon^{-1/(2d)}\rfloor\ge1$, $(2n+2)^d\le4^dn^d\le4^d\varepsilon^{-1/2}$, so the second term is at most
$4^d\sqrt\varepsilon$, and the first is at most $(1-c_*)^{\lfloor(\logs n_\varepsilon+2-j_1)/3\rfloor}$ by Theorem~\ref{thm:rate}.
Put $x=\varepsilon^{-1/(2d)}\ge1$. Then $\lfloor x\rfloor\ge x/2$, and $\logs(x/2)\ge\logs x-1$, because for
$x>1$, $\logs x=1+\logs(\ln x)$ and $\ln x\le x/e<x/2$. So $\logs n_\varepsilon\ge\logs x-1$, the exponent is at least
$\lfloor(\logs x+1-j_1)/3\rfloor$, and $1-c_*<1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:occupied}]
The components of $O(\eta)$ are the unions of the balls $B(x,\frac12)$ over the components of $\cG(\eta)$: two closed balls
of radius $\frac12$ meet if and only if their centres are within distance $1$, and only finitely many balls meet a
bounded set. So if $0\in O(\eta)$ and the component of $O(\eta)$ containing $0$ meets $\R^d\setminus\Lam_N$, there are
$x_1,\dots,x_k\in\eta$ with $|x_1|\le\frac12$, $|x_t-x_{t-1}|\le1$ and $B(x_k,\frac12)\not\subset\Lam_N$, so that
$|x_k|_\infty>N-\frac12>N-1$. Then $0,x_1,\dots,x_k$ is a path in $\cG(\eta\cup\{0\})$ to a point outside $\Lam_{N-1}$, which is
the event of $\theta_{N-1}$. Apply Theorem~\ref{thm:rate} with $N-1$ in place of $N$.
\end{proof}

\begin{remark}[the type of the rate]\label{rem:type}
Both exponentials in $r(m)$ come from the extension estimate: $\cL$ must beat the seed cost
$c_0(\lambda)^{-1}=e^{\Theta(m^d)}$, and $R$ must beat the cost $e^{\lambda\cL}$ of emptying an entrance region of volume
$\cL$. So $\ln\ln m_{i+1}$ grows like a power of $m_i$, which is why the rate is of type $\exp(-c\logs N)$. A bound of
order $(\log N)^{-c}$, let alone a polynomial bound, would need a finite-size criterion in which consecutive scales are
much closer; for the lattice, \cite{PeiRate} shows that the bound this method produces is exactly of type
$\exp(-\Theta(\logs N))$.
We have not written out the analogue of Theorem~\ref{thm:rate} for random radii.
\end{remark}

\section{Remarks and open problems}\label{sec:remarks}

\subsection{Where the hypotheses are used}

Coupier, Henry, Jahnel and K\"oppl note that the arguments for $\theta(p_c)=0$ ``rely on the independence of the
edges and on correlation inequalities''~\cite[\S2.3]{CoupierEtAl2026}. For the Boolean model both are available in
Poisson form. In the proofs of Theorems~\ref{thm:fixed}, \ref{thm:radii} and~\ref{thm:rate} and of
Corollaries~\ref{cor:continuity}, \ref{cor:modulus} and~\ref{cor:occupied}, the complete list of uses is as follows.
\begin{itemize}
\item \emph{Independence (S1):} the $0$--$1$ law (S4); the formula~\eqref{eq:dense-prob}; the independence of the cell
bits in Lemma~\ref{lem:gluing}; in Lemma~\ref{lem:extension}, the independence of $\xi_j$ and $\zeta_j$ in (b), in Step~3
and in Step~5, and of the success events in Step~4; Lemma~\ref{lem:root} and Lemma~\ref{lem:freshness}; the
converter, Lemma~\ref{lem:converter}.
\item \emph{The Mecke formula:} Corollary~\ref{cor:continuity}, Lemma~\ref{lem:gluing}, (B3) and
Lemma~\ref{lem:lambda-bounds}.
\item \emph{Absolute continuity of the intensity:} null spheres and small cell masses in Lemma~\ref{lem:gluing} and (B3);
null subcube and cube boundaries in~\eqref{eq:dense-prob} and Section~\ref{sec:exploration}.
\item \emph{Harris--FKG (S2):} Lemma~\ref{lem:sqrt}, Claim~\ref{cl:quality}, (g) of Lemma~\ref{lem:extension}, and
Lemma~\ref{lem:root}.
\item \emph{The explicit law on a bounded set (S3):} Lemma~\ref{lem:lower} and Corollary~\ref{cor:continuity}.
\item \emph{Finite range:} Lemma~\ref{lem:exit}; (a) and (c) of Lemma~\ref{lem:extension}; the locality of $\theta_n$ in
Corollaries~\ref{cor:continuity} and~\ref{cor:modulus}; step (a) of Lemma~\ref{lem:converter}; the lower bound in
Lemma~\ref{lem:lambda-bounds}.
\item \emph{Symmetry:} translations and signed coordinate permutations only, in Lemmas~\ref{lem:sqrt},
\ref{lem:lower} and~\ref{lem:relay} and in Corollary~\ref{cor:continuity}.
\end{itemize}
Besides these and local finiteness, no property of the Poisson process is used in these proofs: no BK inequality, no
uniqueness of the infinite cluster, no sharpness, and no insertion tolerance beyond $\Pp_\lambda(\Dense_b(u))>0$.
Corollary~\ref{cor:capacity} rests on Theorem~\ref{thm:radii} at and below $t_c(F)$; above $t_c(F)$, and for its
non-differentiability at $t_c(F)$, it cites~\cite[Theorems~3.2 and~3.4]{LastPenroseZuyev2017}, whose proofs use
uniqueness of the unbounded component, a slab theorem and the BK inequality (Section~\ref{sec:earlier}).

\subsection{Models in which the conclusion fails}

An argument that also proved a false statement would be wrong, so we test ours against models in which the
critical point carries an infinite cluster, or in which there is no critical point.

\emph{Long-range percolation.} One-dimensional long-range percolation with connection probabilities of order
$\beta/|x-y|^2$ has an infinite cluster at $\beta_c$~\cite{AizenmanNewman1986}. It is an independent model, so the gluing
input holds; the proof above also needs finite range and the planar coarse lattice, which needs $d\ge2$. Neither is
available there.

\emph{Unbounded radii.} If $\int\rho^d\,\nu(d\rho)=\infty$, the balls cover $\R^d$ almost surely for every
$\lambda>0$~\cite{Hall1985} (see~\cite[p.~2]{DuminilCopinRaoufiTassion2020}), so $\lambda_c=0$ and the explicit lower
bound of Lemma~\ref{lem:lambda-bounds} and the modulus of Corollary~\ref{cor:modulus} would be false. The argument is
blocked wherever finite range is used. If $\nu$ has unbounded support but $\int\rho^d\,\nu(d\rho)<\infty$, then
$0<\lambda_c<\infty$ (see~\cite[p.~5]{LastPenroseZuyev2017}), and the behaviour at $\lambda_c$ is not covered by our argument.

\emph{The random-cluster model with large $q$.} For $d\ge2$ and $q$ larger than some $Q(d)$, the wired random-cluster
measure has an infinite cluster at its critical point~\cite[Theorem~7.33]{Grimmett2006}, although it is positively
associated, has finite energy, is nearest-neighbour and is invariant under all lattice symmetries. Run with this
measure, the analogue of Lemma~\ref{lem:slab-crit} goes through, with ergodicity in place of (S4). The argument breaks
at two steps, each of which uses the product structure of the Poisson process.
\begin{itemize}
\item \emph{Lowering the parameter (Lemma~\ref{lem:lower}).} Below the critical point the random-cluster measure is
unique and has exponential decay, at a rate bounded below uniformly below the critical
point~\cite[Theorem~7.33 and Proposition~4.28]{Grimmett2006}. A union bound then shows that the slab estimates fail at
every subcritical parameter once $r$ is large, although they hold at the critical point under the wired measure. In
the Poisson model, (S3) holds because the restriction to a bounded box has an explicit law, continuous in $\lambda$.
\item \emph{Freshness (Lemma~\ref{lem:freshness}).} The conditional law of an unrevealed cube given the revealed ones is a
random-cluster measure with a boundary condition that depends on the history.
\end{itemize}
For $q\ge1$ a failure comparison does hold for free random-cluster measures on finite graphs. Jiang, Lang and
Sun~\cite[Corollary~1, (2)]{JiangLangSun2026} prove the joint connection inequality
$\phi(x\lr A,\,x\lr B)\ge\phi(x\lr A)\min_{a\in A}\phi(a\lr B)$ for the free random-cluster measure $\phi$ on a finite
graph with arbitrary edge parameters, and subtracting it from $\phi(x\lr A)$ gives the failure form. Fixing edges open
or closed leaves a free random-cluster measure on the graph obtained by contracting or deleting them. So the gluing input is available in this model, and
the argument still breaks at Lemmas~\ref{lem:lower} and~\ref{lem:freshness}; this sharpens the conclusion above. The
next example shows that positive association and monotonicity alone do not give a failure comparison.

\begin{example}[a shared bit breaks the failure comparison]\label{ex:shared}
Take vertices $o,a_1,a_2,t$, $T=\{t\}$, $A=\{a_1,a_2\}$, and independent bits $Z_1,Z_2$ with $\Pp(Z_i=0)=y$. The edges
$\{a_1,t\}$ and $\{o,a_2\}$ are open if and only if $Z_1=1$, and the edges $\{a_2,t\}$ and $\{o,a_1\}$ are open if and only
if $Z_2=1$. The edge process is increasing in $(Z_1,Z_2)$, hence positively associated. If $Z_1=0$, then $a_1$ can reach
only $o$, and $o$ only $a_1$; so $a_1\lr t$ if and only if $Z_1=1$, and likewise for $a_2$, so $\Pp(a_i\nlr T)=y$. On the
other hand, $(Z_1,Z_2)=(1,1)$ gives $o\lr T$; $(0,1)$ gives $o\lr a_1$ only; $(1,0)$ gives $o\lr a_2$ only; and $(0,0)$
leaves $o$ isolated. So $\Pp(o\lr A,\ o\nlr T)=2y(1-y)>y=\max_a\Pp(a\nlr T)$ for $y<\frac12$. If instead each $Z_i$ opened the
single hyperedge $\{o,a_1,a_2,t\}$, the comparison would hold~\cite[Proposition~2.1]{OpenAIZ3}. In
Lemma~\ref{lem:gluing}, Poisson points with a deterministic adjacency rule discretize to independent site bits, each of
which acts as a single hyperedge.
\end{example}

\subsection{Voronoi percolation}

The continuity of Poisson--Voronoi percolation at $p_c$ in $d\ge3$ is ``an extremely challenging open
problem''~\cite[p.~2]{BuhlerEtAl2025}. Our route does not transfer directly, for the reason of
Example~\ref{ex:shared}. Conditionally on the points, the colours are independent, so a failure comparison holds
quenched, given the environment; but the slab estimates at $p_c$ hold only on average over the environment, and
annealed the points of the other colour act as shared blockers. We have not checked this obstruction in detail, and
it is a heuristic, not a proof that the route fails.

\subsection{Open problems}

\begin{itemize}
\item \emph{Unbounded radii.} Is there an unbounded occupied component at $\lambda_c$ when $\nu$ has unbounded support
and $\int\rho^d\,\nu(d\rho)<\infty$, for some $d\ge3$?
\item \emph{The vacant set.} Is there an unbounded vacant component at the vacant critical intensity in $d\ge3$? Vacant
connectivity is not a cluster structure of independent hyperedges, and nothing here applies.
\item \emph{Soft connections.} In the random connection model with a connection function of bounded support, points
are joined independently with probability depending on their distance. The gluing input is available, since sites
and edges are independent hyperedges, but the seed step needs a different construction: a dense box no longer
connects every point inside it.
\item \emph{Other grains.} We expect Theorem~\ref{thm:radii} to extend to bounded random grains that contain a ball of
fixed radius with positive probability and have a law invariant under signed coordinate permutations, but we have not
written this out.
\item \emph{Better rates.} Theorem~\ref{thm:rate} gives a rate of type $\exp(-c\logs N)$. A bound of order
$(\log N)^{-c}$, or polynomial decay of $\theta_N(\lambda_c)$, for some $3\le d<d^*$ remains open; see
Remark~\ref{rem:type} and~\cite{PeiRate}.
\end{itemize}

\appendix

\section{Proof of the relay lemma}\label{app:relay}

\begin{proof}[Proof of Lemma~\ref{lem:relay}]
The hypotheses and (H4) are invariant under translations and signed coordinate permutations, so we may assume
$c_v=0$ and $c_x=20r\,e_1$; then $D=[-10r,30r]\times[-10r,10r]^{d-1}$. We define boxes
$P_0=B_v,P_1,\dots,P_{d+10}\subset B_x$ such that Lemma~\ref{lem:extension} applies with $B=P_i$ and $T=P_{i+1}$ for each
$0\le i<d+10$. Recall that $r>100(d+10)(R+1)$.

\emph{$d$ contractions.} For $0\le t\le d$ let $P_t=\prod_h[-a_{t,h},a_{t,h}]$ with $a_{t,h}=2r+t(R+1)$ for $h\le t$ and
$a_{t,h}=4r+t(R+1)$ for $h>t$; so $P_0=\Lam_{4r}=B_v$. Fix $1\le t\le d$ and $u\in P_{t-1}^{(R)}$. Then
$|u_h|\le a_{t-1,h}+R=a_{t,h}-1$ for $h\ne t$, and $|u_t|\le4r+t(R+1)-1$. Take $\ell=2r$ and $\fo=(t,\sigma,\varepsilon)$ with
$\sigma=-\operatorname{sign}(u_t)$ and $\varepsilon_h=-\operatorname{sign}(u_h)$, where $\operatorname{sign}(0)=1$. For
$z\in F^+_\fo(u,2r)$:
\begin{itemize}
\item the normal coordinate $z_t$ lies between $u_t-\operatorname{sign}(u_t)\,2r$ and $u_t-\operatorname{sign}(u_t)(2r+1)$, so
$|z_t|\le\max(2r+1,|u_t|-2r)\le\max(2r+1,2r+t(R+1)-1)\le a_{t,t}$;
\item for $h\ne t$, $z_h$ lies between $u_h$ and $u_h-\operatorname{sign}(u_h)(2r+1)$, so
$|z_h|\le\max(|u_h|,2r+1)\le a_{t,h}$.
\end{itemize}
Hence $F^+_\fo(u,2r)\subset P_t$. Moreover $|u|_\infty\le4r+d(R+1)$, so
$\Lam_{2r+1}(u)\subset\Lam_{6r+d(R+1)+1}\subset\Lam_{10r}\subset D$, and likewise $P_{t-1}^{(R)}\subset D$. So
Lemma~\ref{lem:extension} applies to $(B,T)=(P_{t-1},P_t)$. Note that $P_d=\Lam_{2r+d(R+1)}$.

\emph{Ten translations.} For $0\le i\le10$ let $z_i=2r\,i\,e_1$, $w_i=2r+(d+i)(R+1)$ and $P_{d+i}=\Lam_{w_i}(z_i)$, which is
consistent at $i=0$. Fix $1\le i\le10$ and $u\in P_{d+i-1}^{(R)}=\Lam_{w_i-1}(z_{i-1})$. Take $\ell=2r$ and
$\fo=(1,+1,\varepsilon)$ with $\varepsilon_h=-\operatorname{sign}(u_h)$ for $h\ge2$. For $z\in F^+_\fo(u,2r)$:
\begin{itemize}
\item $z_1-u_1\in(2r,2r+1]$, so $z_1-(z_i)_1=(u_1-(z_{i-1})_1)+(z_1-u_1-2r)\in(-(w_i-1),w_i]$;
\item for $h\ge2$, $|z_h|\le\max(|u_h|,2r+1)\le\max(w_i-1,2r+1)\le w_i$.
\end{itemize}
Hence $F^+_\fo(u,2r)\subset P_{d+i}$. The cube $\Lam_{2r+1}(u)$ has first coordinates in
$[-w_{10}-2r,\,18r+w_{10}+2r]\subset[-10r,30r]$ and transverse coordinates of absolute value at most $w_{10}+2r<10r$,
because $w_{10}=2r+(d+10)(R+1)<3r$. So $\Lam_{2r+1}(u)\subset D$ and $P_{d+i-1}^{(R)}\subset D$, and
Lemma~\ref{lem:extension} applies to $(B,T)=(P_{d+i-1},P_{d+i})$.

\emph{Conclusion.} $z_{10}=c_x$ and $w_{10}<4r$, so $P_{d+10}\subset B_x$. If $o\lr P_0$ but $o\nlr P_{d+10}$, then
$o\lr P_i$ and $o\nlr P_{i+1}$ for some $0\le i<d+10$. A union bound over the $d+10$ applications of
Lemma~\ref{lem:extension}, each with $D$ as given (its hypotheses $D\subset H$, $F\cap D=\varnothing$ and $o\in F$ hold),
gives the claim.
\end{proof}

\section{Counting the scales}\label{app:count}

Let $a_d=\ln\bigl(1/(1-e^{-\lambda_-s^d/2})\bigr)$ and, for $m\ge1$,
\begin{equation}\label{eq:Phi}
\Phi_d(m)=\ln(\lambda_++1)+\ln\frac{17\cdot4^d}{\beta_d(1-e^{-\lambda_-/2})}+d\ln(2m)+a_d(2mn_d)^d.
\end{equation}

\begin{lemma}\label{lem:count}
Let $d\ge2$ and $j_1(d)=2+\logs\Phi_d(1)$. Then $k(N)\ge\lfloor(\logs N+2-j_1(d))/3\rfloor$ for every $N\ge1$.
\end{lemma}
\begin{proof}
Write $m'=10r(m)+1=1000(d+10)(R+1)+11\le1001(d+10)(R+1)$ for the successor of $m$.

\emph{One step.} With $X=4e^{\lambda_+\cL}/\beta_d\ge1$ we have $R+1\le(m+3)X$, so
\[
\ln m'\le\lambda_+\cL+\ln(4/\beta_d)+\ln\bigl(1001(d+10)\bigr)+\ln(m+3)\le(\lambda_++1)\cL,
\]
because $\cL\ge16(8m)^d/\beta_d$ dominates the three logarithms. Since
$\cL\le\frac{17}{16}\cdot16\cdot4^dV/(\beta_dc_-(1-e^{-\lambda_-/2}))$ and $\ln(1/c_-(m))=a_d(2mn_d)^d$, this gives
$\ln\ln m'\le\Phi_d(m)$. Also $\Phi_d(m)\le P_dm^d$ for $m\ge1$, where
\[
P_d=\ln(\lambda_++1)+\ln\frac{17\cdot4^d}{\beta_d(1-e^{-\lambda_-/2})}+d\ln2+d+a_d(2n_d)^d,
\]
since $\ln m\le m^d$. The map $m\mapsto m-d\ln m$ is increasing for $m\ge d$, so $P_dm^d\le e^m$ for all $m\ge m_{\rm check}(d)$,
the least $m\ge d$ at which this holds. For such $m$, $m'\le\exp(\exp(e^m))=\exp^{(3)}(m)$.

\emph{First step.} $\ln\ln m_1\le\Phi_d(1)$, so $\logs m_1\le j_1(d)$.

\emph{Every $m_i$ with $i\ge1$ is at least $m_{\rm check}(d)$.} Put $A=16\cdot8^d/(\beta_d(1-e^{-\lambda_-/2}))$ and
$b=a_d(2n_d)^d$. Since $V(1)=2^d$ and $c_-(1)=e^{-b}$, $\cL(1)=\lfloor Ae^b\rfloor+1>Ae^b$. Next,
$P_d=\ln(\lambda_++1)+\ln(17/16)+\ln A+d+b$. Here $1/\beta_d=2\cdot10^{17}(d+10)$, so $A>16\cdot8^d/\beta_d>10^{18}\cdot8^d$;
$n_d\le d+1$, as $\sqrt{d+3}\le d+1$, so $\lambda_++1\le20(d+1)^d$ and $\ln(\lambda_++1)\le\ln20+d\ln(d+1)<3+d^2$. With
$d^2\le8^d$ this gives $\ln(\lambda_++1)+\ln(17/16)+d<4+2d^2\le6\cdot8^d<A/2$, and $\ln A\le A/e<A/2$. Hence
$P_d<A+b\le A(1+b)\le Ae^b<\cL(1)$. Further $m_1=10r(1)+1>R(1)>4e^{\lambda_+\cL(1)}/\beta_d>e^{\lambda_+\cL(1)}$ and $\lambda_+>1$,
so $\ln m_1>\cL(1)>P_d>0$. Then $\ln P_d<\ln\ln m_1<\ln m_1$, so $\ln P_d+d\ln m_1<(d+1)\ln m_1\le m_1$, the last step
because $x=\ln m_1>\cL(1)>A>2(d+1)$ and $e^x\ge x^2/2\ge(d+1)x$. So $P_dm_1^d<e^{m_1}$ with $m_1>d$, that is,
$m_{\rm check}(d)\le m_1$; and $m_i\ge m_1$ for $i\ge1$, since $m_{i+1}>R(m_i)>m_i$.

\emph{Count.} By induction, $m_k\le\exp^{(3(k-1))}(m_1)\le\exp^{(3k-3+j_1)}(1)$ for $k\ge1$. If $\logs N\ge3k-2+j_1$, then
$N>\exp^{(3k-3+j_1)}(1)\ge m_k$, so $k(N)\ge k$. Hence $k(N)\ge\lfloor(\logs N+2-j_1)/3\rfloor$.
\end{proof}

Table~\ref{tab:constants} lists the quantities of the proof for some dimensions, computed with exact rational
arithmetic for the budgets (H1)--(H2) and $60$-digit floating point for the logarithmic quantities; the computation also
checks numerically each step of the argument that $m_{\rm check}(d)\le m_1$. In particular $j_1(d)=5$ for $2\le d\le6$ and
$j_1(d)=6$ for $7\le d\le12$ and $d=20$.

\begin{table}[H]
\centering\small
\begin{tabular}{rrrrrrrr}
\toprule
$d$ & $n_d$ & $\lambda_-$ & $\lambda_+$ & $a_d$ & $\Phi_d(1)$ & $j_1(d)$ & $m_{\rm check}(d)$\\
\midrule
2 & 3 & 0.31831 & 165.79 & 4.0439 & 201.93 & 5 & 10\\
3 & 3 & 0.23873 & 497.36 & 5.4236 & 1231.37 & 5 & 16\\
4 & 3 & 0.20264 & 1492.1 & 6.6845 & 8726.43 & 5 & 22\\
5 & 3 & 0.18998 & 4476.2 & 7.8473 & 61086.8 & 5 & 28\\
6 & 3 & 0.19351 & 13428.7 & 8.9273 & 416582.7 & 5 & 35\\
7 & 4 & 0.21165 & $3.018\cdot10^{5}$ & 11.950 & $2.506\cdot10^{7}$ & 6 & 44\\
10 & 4 & 0.39213 & $1.932\cdot10^{7}$ & 15.492 & $1.663\cdot10^{10}$ & 6 & 66\\
11 & 4 & 0.53076 & $7.726\cdot10^{7}$ & 16.576 & $1.424\cdot10^{11}$ & 6 & 73\\
20 & 5 & 38.749 & $1.757\cdot10^{15}$ & 29.225 & $2.922\cdot10^{21}$ & 6 & 150\\
\bottomrule
\end{tabular}
\caption{Constants of Theorem~\ref{thm:rate} and Lemma~\ref{lem:count} (rounded). The rows $d=8,9,12$ are omitted; they
also have $j_1=6$.}
\label{tab:constants}
\end{table}

{\small\raggedright

}

\end{document}